\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Orbit-normalized two-point connectivity of the critical four-state random-cluster model on bi-periodic isoradial graphs},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, four-state Potts model, isoradial graphs, universality, connection probabilities, conformal loop ensemble}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{setup}[theorem]{Setup}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\Ext}{\operatorname{ext}}
\newcommand{\dCN}{d_{\mathrm{CN}}}
\newcommand{\du}{d^{\mathrm u}}
\newcommand{\dH}{d_{\mathrm H}}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\cN}{\mathcal N}
\newcommand{\eps}{\varepsilon}
\newcommand{\lra}{\leftrightarrow}
\newcommand{\nlra}{\not\leftrightarrow}
\newcommand{\Sq}{\mathsf S}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\noteDOI}{\doi{10.5281/zenodo.25595585}}
\title{Orbit-normalized two-point connectivity of the critical\\four-state random-cluster model on bi-periodic isoradial graphs}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 24, 2026\\[2pt]\small Version 3\\[2pt]\url{https://doi.org/10.5281/zenodo.25595597}}
\begin{document}
\maketitle
\begin{abstract}
Let \(G\) be a bi-periodic isoradial graph and consider the critical random-cluster model with cluster weight \(q=4\) and isoradial edge weights on the rescaled graph \(\delta G\). Divide the probability that two vertices near \(x\) and \(y\) are connected by the geometric mean of the probabilities that each of them is connected to its translate by a period vector of length close to one. We prove that this ratio converges to \(|x-y|^{-1/4}\) as \(\delta\to0\). Through the Edwards--Sokal coupling, the four-state Potts spin two-point function therefore has the exponent \(1/4\) on every bi-periodic isoradial graph, including the triangular and hexagonal lattices, once it is normalized in a lattice-dependent way that cancels between points of the same translation orbit. The proof uses two results from preprints of other authors which are not yet refereed: the coupling of Hansen and Manolescu between the model on \(G\) and on the square lattice, and the convergence of the square-lattice loops to the full-plane nested CLE\(_4\), which they deduce from a theorem of Averous, Duminil-Copin, He, Lammers and Manolescu. On the square lattice only the second is needed. It rests in turn on the work of Duminil-Copin, Kozlowski, Lammers and Manolescu on the six-vertex height function, also a preprint. Additional arguments for the proof of the coupling are given in a companion note, which is also not refereed. The proof also uses our own earlier preprints. The proof factorizes the connection probability through a local one-arm factor that is constant on translation orbits; for this we carry a ratio-mixing estimate under a one-arm conditioning from the square lattice to \(G\), using the box-crossing estimates of Duminil-Copin, Li and Manolescu. The remaining two-ball probability is moved from the square lattice to \(G\) with the oriented coupling. On the square lattice, a new estimate that excludes two macroscopic loops near one turns convergence of loop ensembles into a bijection of macroscopic loops. The exponent is computed in the continuum: exact scale invariance of the full-plane CLE\(_4\) makes the limiting two-ball ratio a power of the distance, and the law of the conformal radii of nested CLE\(_4\) loops, due to Schramm, Sheffield and Wilson, gives the one-arm exponent \(1/8\) that fixes the power.
\end{abstract}
\section{Introduction}\label{sec:intro}

The two-point function of a critical lattice model is expected to decay with an exponent that does not depend on the lattice. For the critical random-cluster model with cluster weight \(q=4\), which is the random-cluster representation of the four-state Potts model, the predicted exponent of the connection probability is \(1/4\), twice the one-arm exponent \(1/8\). On the square lattice the corresponding statement is Proposition~1.3 of Chen, Duminil-Copin, He, Jacopin, Krachun, Manolescu and Xia \cite{cdh}. We prove the same exponent on every bi-periodic isoradial graph, after a normalization that depends on the lattice but cancels between points of the same translation orbit. The proof uses two results from preprints of other authors which are not yet refereed: a coupling of Hansen and Manolescu \cite{hm}, and the convergence of the square-lattice loops to CLE\(_4\), which is due to Averous, Duminil-Copin, He, Lammers and Manolescu \cite{adhlm} and is stated in the plane in \cite{hm}. Section~\ref{sec:conditional} states both results. The proof also uses our own earlier preprints \cite{p1,p2}.

\subsection{Main result}

An embedded planar graph is \emph{isoradial} if every face is inscribed in a circle of radius one whose centre lies in the face \cite[Section~1.2]{hm}. It is \emph{bi-periodic} if it is invariant under translation by two linearly independent vectors; we write \(T\) for its group of translations, a lattice in \(\R^2\). Examples are the square lattice \(\sqrt2\,\Z^2\), the triangular lattice and the hexagonal lattice, each scaled so that its faces have circumradius one, and every bi-periodic rhombic tiling of the plane gives two of them \cite[Section~2.1]{hm}. Each edge \(e\) of an isoradial graph subtends an angle \(\theta_e\in(0,\pi)\) at the centres of its two adjacent faces. The critical random-cluster model with cluster weight \(q=4\) and isoradial weights gives the edge \(e\) the parameter
\begin{equation}\label{eq:weights}
 p_e=\frac{2\pi-2\theta_e}{2\pi-\theta_e}
\end{equation}
\cite[Section~2.4]{hm}, which equals \(2/3\), \(1/2\) and \(4/5\) on the square, triangular and hexagonal lattices \cite[p.~2 and Corollary~1.3]{hm}. For \(1\le q\le4\) and a bi-periodic isoradial graph \(G\), the model has a unique infinite-volume measure and no infinite cluster \cite[Theorem~1.1]{dlm}. For \(\delta>0\) we write \(\phi^\delta\) for this measure on the rescaled graph \(\delta G\), and \(v\lra w\) for the event that the vertices \(v\) and \(w\) lie in the same open cluster.

\begin{theorem}\label{thm:main}
Let \(G\) be a bi-periodic isoradial graph with translation group \(T\), let \(q=4\), and let \(t_\delta\in T\) satisfy \(\delta t_\delta\to e_1:=(1,0)\) as \(\delta\to0\). For a vertex \(v\) of \(\delta G\) put
\[
 a_\delta(v):=\phi^\delta[v\lra v+\delta t_\delta]^{1/2}.
\]
Then for all distinct \(x,y\in\R^2\) and all vertices \(v_\delta,w_\delta\) of \(\delta G\) with \(v_\delta\to x\) and \(w_\delta\to y\),
\begin{equation}\label{eq:main}
 \lim_{\delta\to0}\frac{\phi^\delta[v_\delta\lra w_\delta]}{a_\delta(v_\delta)\,a_\delta(w_\delta)}=|x-y|^{-1/4}.
\end{equation}
\end{theorem}

The proof uses two results from preprints of other authors, the statements (H1) and (H2) of Section~\ref{sec:conditional}. They are not refereed, and their proofs were checked with AI tools only. The check found that the printed proofs need additional arguments, which are not all written out. Section~\ref{sec:status} describes this. The proof also uses our own preprints \cite{p1,p2}, which are not refereed either.

Theorem~\ref{thm:main} says three things.

\emph{Universality of the exponent.} The limit is the same function on every bi-periodic isoradial graph. On the square lattice it is the limit in \cite[Proposition~1.3]{cdh}, which states \(f(\delta)^{-2}\phi_{\delta\Z^2}[0\lra x_\delta]\to|x|^{-1/4}\) for a function \(f(\delta)=\delta^{1/8+o(1)}\). Through the Edwards--Sokal coupling (Remark~\ref{rem:potts}) the connection probability is the spin two-point function of the four-state Potts model, so the spin-correlation exponent \(1/4\) holds, in the orbit-normalized sense, beyond the square lattice, for instance on the triangular and hexagonal lattices.

\emph{A lattice-dependent normalization that cancels on orbits.} We do not claim that \(\phi^\delta[v_\delta\lra w_\delta]\) behaves like a fixed power of \(\delta\) times \(|x-y|^{-1/4}\). At \(q=4\) the one-arm probability is expected to carry a logarithmic correction \cite[p.~3]{cx}, and the microscopic environment of a vertex enters through a local factor. The proof writes the connection probability as a product of a local factor for each endpoint and a macroscopic quantity (Proposition~\ref{prop:factor}). The local factor depends on the vertex only through its orbit under \(T\), and \(v\) and its translate \(v+\delta t_\delta\) lie in one orbit. Dividing by \(a_\delta(v)a_\delta(w)\) therefore removes both local factors, whatever orbits \(v\) and \(w\) belong to (the hexagonal lattice has two vertex orbits), together with any common dependence on \(\delta\). Chen and Xia use the same normalization, the two-point function at unit macroscopic distance, for the multi-point functions of the fuzzy four-state Potts model on the square lattice \cite[(2.2) and Theorem~2.2]{cx}.

\emph{Scaling of the macroscopic part.} The macroscopic quantity converges to a functional of the full-plane nested conformal loop ensemble CLE\(_4\), the same functional on every graph. We compute its exponent in the continuum (Theorem~\ref{thm:ratio}): it is twice the one-arm exponent \(1/8\) of the nested CLE\(_4\).

\begin{remark}[Potts spins]\label{rem:potts}
Colour the open clusters of \(\omega\sim\phi^\delta\) independently and uniformly with four colours \cite{es}. For the resulting four-state Potts configuration \(\sigma\) on \(\delta G\),
\[
 \PP[\sigma_v=\sigma_w]-\tfrac14=\tfrac34\,\phi^\delta[v\lra w],
\]
since two vertices in different clusters receive independent colours. Theorem~\ref{thm:main} therefore holds with \(\phi^\delta[v\lra w]\) replaced everywhere by \(\PP[\sigma_v=\sigma_w]-\frac14\). The same holds for the two-state projection of \cite{cx}, which assigns independent fair signs \(S\) to the clusters, so that \(\E[S_vS_w]=\phi^\delta[v\lra w]\).
\end{remark}

\begin{remark}[Other reference vectors]\label{rem:other-e}
If \(\delta t_\delta\to e\ne0\) instead of \(e_1\), the same proof gives the limit \(|x-y|^{-1/4}|e|^{1/4}\) in \eqref{eq:main}: in Section~\ref{sec:proof} take \(d_0\le\min(|x-y|,|e|,1)/5\) and use Theorem~\ref{thm:ratio} twice.
\end{remark}

\begin{remark}[Bi-periodicity]\label{rem:periods}
Hansen and Manolescu define bi-periodicity with periods in \(\Z^2\) \cite[p.~2]{hm}. Their proof of \cite[Corollary~1.2]{hm} applies their Theorem~1.1 to rotations of a bi-periodic graph, whose periods are in general not in \(\Z^2\), so we read the definition with periods in \(\R^2\). A reader who prefers the literal reading may restrict Theorem~\ref{thm:main} to graphs with periods in \(\Z^2\); the lattice \(\Sq\) used throughout has periods in \(\Z^2\).
\end{remark}

\subsection{The two inputs from preprints}\label{sec:conditional}

Theorem~\ref{thm:main} rests on the following two statements, which are due to Hansen and Manolescu \cite{hm} and to the authors of the works they use. Write \(\Sq\) for the square lattice \(\sqrt2\,\Z^2\) rotated by \(\pi/4\), the isoradial square lattice of \cite[Section~2.1]{hm}, and \(\phi^\delta_{\Sq}\) for its critical measure, whose edge parameter is \(2/3\). Loops, their orientation and the Camia--Newman distance \(\dCN\) are recalled in Sections~\ref{sec:loops-def} and~\ref{sec:CN}.

\begin{description}
\item[(H1)] Hansen--Manolescu \cite[Theorem~1.1]{hm}: \emph{``Fix \(q\in[1,4]\). For any bi-periodic isoradial graph \(G\), there exists \(c>0\) such that, for all \(\delta\le1\), \(\dCN(\phi^\delta_G,\phi^\delta_{\sqrt2\Z^2})\le\delta^c\).''} Here the loops are oriented so that the dual open edges lie on their left, the distance between two loops is an infimum over orientation-preserving reparametrizations, and \(\dCN\) between configurations is two-sided \cite[pp.~2--3]{hm}. We use it at \(q=4\).
\item[(H2)] Hansen--Manolescu \cite[Corollary~1.3]{hm} for \(G=\Sq\) and \(q=4\): \emph{as \(\delta\searrow0\), the loops of \(\phi^\delta_{\Sq}\) converge in law, for the distance \(\dCN\), to the full-plane nested CLE\(_4\)}, that is, the distance \(\dCN\) between the two laws tends to \(0\). We use it only for the square lattice and only after forgetting orientations, which does not increase distances. It comes from a theorem of Averous, Duminil-Copin, He, Lammers and Manolescu \cite[Theorem~1.2]{adhlm} in bounded domains, and from the fact that the full-plane CLE\(_4\) is the local limit of the process in increasing domains \cite[p.~4]{hm}. The theorem in domains holds, and is used here, for Jordan domains \(D\) and discrete domains \(D_\delta\) whose boundary curves converge uniformly to \(\partial D\). Convergence of the domains in the sense of Carath\'eodory alone is not enough for the statement on all loops of \(D_\delta\), since \(D_\delta\) may contain a further region which is joined to the rest by a closing channel.
\end{description}

We do not use the oriented content of \cite[Corollary~1.3]{hm}. 

\emph{Which results use which input.} The factorization of the connection probability (Proposition~\ref{prop:factor}) and the estimate against doubling (Proposition~\ref{prop:ND}) use neither. The results on the square lattice use the convergence (H2) and not the coupling: Propositions~\ref{prop:LF}, \ref{prop:MS} and~\ref{prop:SS}, all of Section~\ref{sec:Z} with Theorem~\ref{thm:ratio}, and Theorem~\ref{thm:main} for \(G=\Sq\), where (H1) is not needed. The coupling (H1) is needed exactly for the passage to other graphs, that is, for Proposition~\ref{prop:C}, Corollary~\ref{cor:SG} and Theorem~\ref{thm:main} on a general \(G\), which use both.

\subsection{Status of the inputs}\label{sec:status}

The statements (H1) and (H2) are proved in \cite{hm} with results of \cite{adhlm,adhlm2,dkkmo,dklm}. None of these preprints is refereed so far. The proofs were checked in the range used here with AI tools; no person has repeated this check. The check found points in the printed proofs which need an additional argument, and two statements which have to be weakened: the convergence of domains in (H2), and an estimate of \cite{cmp} on which the constant in \cite[Theorem~4.4]{dklm} rests. The check does not replace peer review.

For (H1), the additional arguments are written out in our companion note \cite{note}. They concern crossing estimates with constants that do not depend on the arrangement of the rows, the incipient infinite cluster in a half-plane, the resampling near extremal points and the equality of two drifts in \cite{dkkmo}, and, in \cite{hm}, crossing estimates near the lines between blocks and the passage to a graph with batches of parallel tracks. With these arguments, the check covers the whole proof of \cite[Theorem~1.1]{hm}. Appendix~\ref{app:inputs} lists what is used. 

For (H2) the main points are the following. In each case the check found an additional argument which closes the point. These arguments are not written out here or in \cite{note}, except for the points in \cite{dkkmo}, so a reader who wants a complete proof of (H2) has to supply them. An entry means that we needed an argument beyond the printed text, not that the statement is wrong. The results are needed only at \(\mathbf c=2\) and, in domains, only for constant boundary values.
\begin{itemize}
\item In \cite{dkkmo}: the points treated in \cite[Sections~2 to~9]{note}.
\item In \cite{dklm}: Lemma~7.4, where only even shifts can be used; the variational principle (Proposition~25.1), for which the paper refers to the literature, and the splitting of ridges (Lemma~26.4), both used for the variance; the constant in Theorem~4.4, for which the estimate of \cite[Proposition~27(ii)]{cmp} has to be replaced by a weaker one; and Sections~21 to~23, on which see below.
\item In \cite{adhlm2}: Lemmas~3.8 and~3.9; the reference given for (113); the conditioning in (60) and the bounds of Lemmas~4.3 and~4.7, with their use in Proposition~10.1; and in Section~10.4 the use of Proposition~10.2 for random domains and the passage from correlations to the law of the field.
\item In \cite{adhlm}, Section~2.4: the precompactness of the loops and the convergence of the fields inside them; the contribution of small loops; the independence of the fields in the several components which one limit loop can enclose; the topological condition in the uniqueness of the local set; the fact that each loop encloses one component only, for which we used the argument of \cite[(20.3)]{oai}; and convergence of the loops as curves.
\item In \cite[p.~4]{hm}: the passage from domains to the plane, which is stated there in one line.
\end{itemize}
There are further points of the same kind in Sections~2, 6, 18 to~20, 25 and~26 of \cite{dklm} and in Sections~3 to~8 of \cite{adhlm2}. We leave out misprints and corrections of constants.

The rotation invariance of the height correlations at \(\mathbf c=2\) is quoted in \cite{adhlm2} and \cite[Theorem~4.1]{dklm} from a paper which is not publicly available as far as we know; we used instead Section~16 of the preprint \cite{oai}, which derives it from \cite{dkkmo}. Two points there need an additional argument as well. Lemma~16.2 takes the limit of the six-vertex measures on tori from a remark after \cite[Theorem~2.2]{dklm}, for which \cite{dklm} refers to the literature. Lemma~16.4 quotes from \cite{dkkmo} that the linear map \(M_{\pi/2,\alpha}\) of Appendix~\ref{app:inputs} is the identity. A proof for every fixed angle \(\alpha\) is in \cite[Theorem~9.1]{note}, and only fixed angles are needed. The preprint \cite{oai} is not refereed. A public audit \cite{jardine} reports no gap in \cite{oai}. It disputes an estimate in another manuscript of the same release, on the range \(1\le q<4\). A similar estimate appears in \cite[Section~9.3]{oai}, which is not used in its Section~16.

The limit of the six-vertex height function at \(\mathbf c=2\) in the full plane is a Gaussian free field by \cite[Theorem~2.8]{dklm}. Its proof uses the regularity estimates \cite[Theorem~4.5 and Corollary~4.7]{dklm} and the mixing estimate \cite[Theorem~4.8]{dklm}, which are proved in Sections~21 to~23 there. The check includes these results at \(\mathbf c=2\). It does not rest on the printed proofs: it found a different proof, from the representation of the heights by independent random signs on the loops of the random-cluster model and from crossing estimates for that model.

All other inputs are published and refereed \cite{dlm,dm,kw,mww,ssw,she,sw}, or are proved in our earlier papers \cite{p1,p2}, which are preprints and not refereed, and which we cite with exact locators. Besides the facts on conformal loop ensembles listed in Section~\ref{sec:cle-facts}, Section~\ref{sec:Z} uses the identification of the branching-SLE and loop-soup constructions of CLE\(_\kappa\) \cite[Theorems~1.4 and~1.6]{sw}, the law of the conformal radii of the nested loops around a point \cite[Proposition~1 and Theorem~1]{ssw}, the renewal structure and the local limit of the nested CLE \cite[Sections~3.1 and~3.2]{kw}, and the Koebe bounds, the nesting estimate and the overshoot estimate of \cite[Corollaries~2.2 and~2.4 and Lemma~2.5]{mww}. The relevant statements of \cite{p1} are proved there on \(\Z^2\) for \(1\le q<4\); their proofs use only box-crossing and mixing estimates that hold on \(G\) at \(q=4\), and we rerun them on \(G\) in Section~\ref{sec:lattice}. The loop-count estimates of \cite{p2} are stated for \(1\le q\le4\).

\subsection{Strategy}

Fix \(x\ne y\) and a small radius \(\rho>0\). Write \(Y^G_\delta(a,b;\rho)\) for the probability that some open cluster of \(\delta G\) contains vertices in both open discs \(B_\rho(a)\) and \(B_\rho(b)\).

\emph{Step 1: local factorization} (Section~\ref{sec:lattice}). We show (Proposition~\ref{prop:factor})
\[
 \phi^\delta[v\lra w]=\bigl(1+O((\rho/d_0)^c)\bigr)\,\theta_\delta(v,\rho)\,\theta_\delta(w,\rho)\,Y^G_\delta(v,w;\rho)\qquad(|v-w|\ge4d_0),
\]
where \(\theta_\delta(v,\rho)\) is the probability that \(v\) reaches distance \(\rho^{2/3}d_0^{1/3}\) under the incipient-infinite-cluster law of a primal arm from the disc \(D(v,\rho)\). Translation by \(T\) maps everything to itself, so \(\theta_\delta\) is constant on \(T\)-orbits. On \(\Z^2\) this is \cite[Lemma~3.2]{p1}, built on the one-arm ratio mixing estimate \cite[Lemma~A.1]{p1}. Both proofs use only FKG, the domain Markov property, comparison of boundary conditions, box-crossing estimates uniform in boundary conditions, and the mixing estimate of Duminil-Copin and Manolescu \cite[Proposition~2.9]{dm}. On \(G\) the box-crossing estimates are those of Duminil-Copin, Li and Manolescu \cite[Theorem~1.1]{dlm}, and we rerun the proof of \cite[Proposition~2.9]{dm} on \(G\) (Proposition~\ref{prop:mix}). With the factorization, the ratio in \eqref{eq:main} equals \(1+O((\rho/d_0)^c)\) times \(Y^G_\delta(v,w;\rho)\) divided by the geometric mean of \(Y^G_\delta(v,v+\delta t_\delta;\rho)\) and \(Y^G_\delta(w,w+\delta t_\delta;\rho)\).

\emph{Step 2: the two-ball probability} (Sections~\ref{sec:loops}--\ref{sec:limits}). We show that \(Y^G_\delta(a_\delta,b_\delta;\rho)\to Y(x,y;\rho)\), a functional of the full-plane CLE\(_4\) that counts colour classes of loops whose clusters meet both discs. Convergence of loop ensembles in \(\dCN\) does not by itself give this: a macroscopic continuum loop may be approximated by several nearby discrete loops, and the parity of the nesting depth, which decides whether a cluster is primal or dual, would then be lost. On the square lattice we exclude such doubling with a new estimate (Proposition~\ref{prop:ND}): by the domain Markov property inside a loop and box-crossing estimates, a macroscopic child loop rarely comes close to the base point of its parent, and the loop-count tail of \cite[Lemma~A.1]{p2} sums this over loops. Together with (H2) this gives a bijection between macroscopic loops (Proposition~\ref{prop:MS}) and the convergence on \(\Sq\) (Proposition~\ref{prop:SS}). We then move to \(G\) with the coupling (H1), which is oriented: two loops of \(G\) near one loop of \(\Sq\) have the same orientation, so they force a loop of the opposite orientation between them, whose partner on \(\Sq\) would double the square-lattice side. The bijection and the loop orientations, which encode primal and dual, therefore pass to \(G\) (Proposition~\ref{prop:C}).

\emph{Step 3: the continuum ratio} (Section~\ref{sec:Z}). Running Steps~1 and~2 on \(\Sq\) itself shows that \(Y(0,re_1;\rho)/Y(0,e_1;\rho)\) has a limit as \(\rho\to0\). Exact scale invariance of the full-plane CLE\(_4\) \cite[Theorem~A.1]{mww} makes this limit multiplicative in \(r\), hence equal to \(r^{-\beta}\), where \(\beta\) is the exponent of \(Y(0,e_1;\rho)\) as \(\rho\to0\). Lattice arm events, carried to the continuum with (H2), bound \(Y(0,e_1;\rho)\) above and below by constant multiples of squares of probabilities that no CLE\(_4\) loop near the origin surrounds a disc of radius comparable to \(\rho\), and the law of the conformal radii of the nested CLE\(_4\) loops \cite{ssw} gives these probabilities the exponent \(1/8\). Hence \(\beta=1/4\) (Theorem~\ref{thm:ratio}). No constant has to be identified.

The limits are taken in the order \(\delta\to0\) first, then \(\rho\to0\). Translation and rotation invariance of the full-plane CLE\(_4\) \cite[Theorem~A.1]{mww} reduce the three two-ball limits in Step~1 to two values of one function, and Step~3 computes their ratio.

\subsection{Credits}

Each technique used here is due to others, and we credit it where it is used. The box-crossing estimates, uniqueness of the infinite-volume measure and absence of infinite clusters on isoradial graphs are due to Duminil-Copin, Li and Manolescu \cite{dlm}. The mixing estimate with boundary conditions and the decision-tree coupling behind it are due to Duminil-Copin and Manolescu \cite[Example~2 and Proposition~2.9]{dm}, and so is the exploration estimate for crossing clusters \cite[(3.3)]{dm} behind the loop-count tail of \cite{p2}. The ratio-mixing estimate under a one-arm conditioning \cite[Lemma~A.1]{p1} is an annular coupling in the tradition of Garban, Pete and Schramm \cite{gps}, and its infinite-volume limit is an incipient infinite cluster in the sense of Kesten \cite{kesten}. The coupling of an isoradial graph with the square lattice is due to Hansen and Manolescu \cite{hm}, and so is the convergence to CLE\(_4\) on all bi-periodic isoradial graphs, which they deduce from the square-lattice convergence of Averous, Duminil-Copin, He, Lammers and Manolescu \cite{adhlm}. That CLE\(_\kappa\) loops are simple and pairwise disjoint for \(\kappa\in(8/3,4]\) is due to Sheffield and Werner \cite{sw}. The nested CLE in the Riemann sphere, and the full-plane nested CLE as the local limit of nested CLEs in growing domains, are due to Kemppainen and Werner \cite{kw}. The full-plane CLE as the unique limit of CLEs in large domains, with its scale, translation and rotation invariance, is due to Miller, Watson and Wilson \cite[Theorem~A.1]{mww}. The construction of CLE\(_\kappa\) by branching SLE\(_\kappa(\kappa-6)\) processes is due to Sheffield \cite{she}, and its identification with the loop-soup construction for \(\kappa\in(8/3,4]\) to Sheffield and Werner \cite{sw}. The law of the log conformal radii of the nested loops around a point, on which our continuum one-arm estimate rests, is due to Schramm, Sheffield and Wilson \cite[Theorem~1]{ssw}, and the nesting and overshoot estimates that we use with it are due to Miller, Watson and Wilson \cite[Corollary~2.4 and Lemma~2.5]{mww}. Relative factorizations of the kind of Step~1 are used on the square lattice at \(q=4\) in \cite[(4.7)--(4.8)]{cdh} and \cite[(3.11)]{cx}. The normalization by the two-point function at unit distance follows Chen and Xia \cite{cx}.

\subsection{Organization}

Section~\ref{sec:setting} fixes notation. Section~\ref{sec:lattice} proves the box-crossing, mixing, ratio-mixing and factorization estimates on \(G\). Section~\ref{sec:loops} collects facts on lattice loops and proves the no-doubling estimate. Section~\ref{sec:cle} collects the CLE\(_4\) facts we need and proves local finiteness of the nested full-plane ensemble. Section~\ref{sec:limits} proves the convergence of the two-ball probabilities, first on the square lattice and then on \(G\). Section~\ref{sec:Z} computes the continuum ratio, Section~\ref{sec:proof} assembles the proof of Theorem~\ref{thm:main}, and Section~\ref{sec:scope} discusses its scope. Appendix~\ref{app:inputs} lists what the proof of (H1) rests on.

\subsection{Changes since version~2}

Version~2 stated Theorem~\ref{thm:main} under the hypotheses (H1) and (H2). They are now used as results of \cite{hm}, with the status described in Section~\ref{sec:status}. Apart from this, the statement and the proof of Theorem~\ref{thm:main} are unchanged, and so are Sections~\ref{sec:setting}--\ref{sec:proof} up to wording, except that (H2) is no longer listed as a hypothesis in Section~\ref{sec:Z}. New are the paragraph in Section~\ref{sec:conditional} on which results use which input, Section~\ref{sec:status} on the status of the inputs, and Appendix~\ref{app:inputs}, which lists what the proof of (H1) rests on and refers to the companion note \cite{note} for the additional arguments. The description of (H2) is corrected: the theorem in domains on which it rests needs uniform convergence of the boundary curves, and version~2 did not say so. Section~\ref{sec:scope} now refers to our later paper on more than two points \cite{p3}.

\section{Setting and notation}\label{sec:setting}

\subsection{Isoradial graphs and boxes}

Throughout, \(G=(V,E)\) is a bi-periodic isoradial graph with translation group \(T\), in the normalization of \cite{hm}: every face is inscribed in a circle of radius one. Its dual \(G^*\) has a vertex at the centre of each face and is again bi-periodic and isoradial \cite[Section~2.1]{hm}. The rhombic tiling \(G^\diamond\) has vertex set \(V\cup V^*\) and an edge from each dual vertex to the vertices of its face; its faces are rhombi of side one \cite[Section~2.1]{hm}. Each edge \(e\in E\) is a diagonal of one rhombus \(R(e)\), and \(\theta_e\) is the interior angle of \(R(e)\) at either of its dual vertices. In particular edges of \(G\) and \(G^*\) have length less than \(2\), and every rhombus has diameter less than \(2\). The same holds after scaling by \(\delta\), with \(2\) replaced by \(2\delta\).

For \(x\in\R^2\) and \(n>0\) we write \(\Lambda_n(x)\) both for the set of vertices of \(G\) in the square \(x+[-n,n]^2\) and for the subgraph of \(G\) that they induce; \(\Lambda_n=\Lambda_n(0)\). For a subgraph \(H\) we write \(E(H)\) for its edges and \(\partial H\) for the set of vertices of \(H\) with a \(G\)-neighbour outside \(V(H)\). Since edges are shorter than \(2\),
\begin{equation}\label{eq:boundary-margin}
 \partial H\cap\Lambda_{n-2}(x)=\varnothing\qquad\text{whenever }V(H)\supset\Lambda_n(x).
\end{equation}
\(B_r(a)\) is the open Euclidean disc of radius \(r\) about \(a\), and \(D(a,r)\) is the set of vertices in it. The vertex boxes \(\Lambda_n(x)\) need not be connected near their boundary, and we never use connectedness of them; scales are real numbers and no integer parts are taken.

\subsection{Random-cluster measures}

For a finite subgraph \(H\) of \(G\), a partition \(\xi\) of \(\partial H\) (the boundary condition) and \(q\ge1\), the random-cluster measure \(\phi^\xi_H\) on \(\{0,1\}^{E(H)}\) gives a configuration \(\omega\) weight proportional to \(q^{k^\xi(\omega)}\prod_e p_e^{\omega_e}(1-p_e)^{1-\omega_e}\), where \(k^\xi(\omega)\) counts the open clusters after the vertices in each block of \(\xi\) are identified \cite[Definition~2.3]{hm}. The edge parameters are the isoradial weights \(p_e=f_q(\theta_e)\) of \cite[Section~2.4]{hm}, given by \eqref{eq:weights} when \(q=4\). Free and wired boundary conditions are \(\xi=0\) and \(\xi=1\). We use three standard properties, valid for \(q\ge1\) on any finite graph and for boundary conditions given by arbitrary partitions \cite[Section~2.1]{dm}: positive association (FKG); the spatial Markov property (SMP), by which the law of the edges of a subgraph given the other edges is the random-cluster measure on the subgraph with the boundary condition induced by the outside \cite[Proposition~2.4]{hm}; and comparison of boundary conditions (CBC), by which \(\phi^\xi_H\) is stochastically dominated by \(\phi^\psi_H\) when every block of \(\xi\) lies in a block of \(\psi\). We also write \(\phi^\xi_H[\,\cdot\mid\omega_{\rm out}]\) for the law given the configuration \(\omega_{\rm out}\) of some of the edges.

For \(1\le q\le4\) the graph \(G\) carries a unique infinite-volume random-cluster measure \(\phi_G\) \cite[Theorem~1.1]{dlm}, \cite[p.~9]{hm}. It is a DLR measure \cite[Definition~2.5]{hm}: given the configuration outside a finite edge set, the law of that edge set is the random-cluster measure with the boundary condition induced by open paths outside. It is invariant under \(T\), which acts by weight-preserving automorphisms, and it has no infinite cluster \cite[Theorem~1.1]{dlm}. The dual configuration \(\omega^*(e^*)=1-\omega(e)\) lives on \(G^*\); finite-volume duality \cite[p.~5]{dlm} and uniqueness on \(G^*\) give that \(\omega^*\) has law \(\phi_{G^*}\), so there is no infinite dual cluster either. We write \(\phi^\delta=\phi_{\delta G}\).

The isoradial square lattice \(\Sq\) is \(\sqrt2\,\Z^2\) rotated by \(\pi/4\), that is the set of \((m,n)\in\Z^2\) with \(m+n\) even, with edges between points at distance \(\sqrt2\). Its dual is \(\Sq+h\) with \(h=(1,0)\), all its angles are \(\pi/2\), and its edge parameter is \(2/3\). So the dual configuration of \(\omega\sim\phi_{\Sq}\) has the law of \(\phi_{\Sq}\) translated by \(h\) (self-duality); at mesh \(\delta\) the shift is \(\delta h\). The measure \(\phi_{\Sq}\) is the image of the critical measure on \(\Z^2\) under \(z\mapsto\sqrt2\,e^{i\pi/4}z\), so statements proved on \(\Z^2\) for rotation-invariant events transfer to \(\Sq\) with radii multiplied by \(\sqrt2\).

\subsection{Loops}\label{sec:loops-def}

The medial graph of \(G\) has a vertex \(m_e\) at the intersection of each edge \(e\) with its dual edge \(e^*\) (the centre of \(R(e)\)); two medial vertices are adjacent when the corresponding rhombi share a side. The loop representation of a configuration \(\omega\) partitions the medial edges into loops and bi-infinite paths that cross no open edge of \(\omega\) and no open edge of \(\omega^*\); they are drawn as pairwise disjoint simple curves, with small turns at the medial vertices \cite[p.~8]{hm}. Under \(\phi^\delta\) there is no infinite primal or dual cluster, so all of them are finite loops. Following \cite[p.~8]{hm}, loops are oriented so that the dual open edges lie on their left. We write \(\cL(\omega)\) for the set of loops.

For a Jordan curve \(\ell\), \(\Int\ell\) and \(\Ext\ell\) are the bounded and unbounded components of \(\C\setminus\ell\); recall \(\Int\ell\subset\conv\ell\), so a loop inside another has no larger diameter. Distinct loops are disjoint, so for distinct loops \(\ell,\ell'\) either \(\ell'\subset\Int\ell\), or \(\ell\subset\Int\ell'\), or their interiors are disjoint. A \emph{child} of \(\ell\) is a loop \(\ell'\subset\Int\ell\) such that no loop \(\ell''\) satisfies \(\ell'\subset\Int\ell''\) and \(\ell''\subset\Int\ell\). Each loop \(\ell\) is the outer boundary of exactly one cluster \(C(\ell)\), primal or dual, the one adjacent to \(\ell\) on its inner side (Lemma~\ref{lem:L1}). We say \(\ell\) has \emph{type~p} if \(C(\ell)\) is a primal cluster and \emph{type~d} otherwise. A loop of type~p has the dual open edges outside it, on its left, so it runs clockwise; loops of type~d run counterclockwise.

For a loop \(\ell\), discrete or continuum, and an open set \(B\subset\R^2\) we say that
\begin{equation}\label{eq:K-meets}
 K(\ell)\text{ meets }B\quad:\Longleftrightarrow\quad B\not\subset\Ext\ell\ \text{ and }\ B\not\subset\Int\ell'\ \text{for every child }\ell'\text{ of }\ell.
\end{equation}
The notation recalls the gasket of a loop used in \cite[Section~2]{p1}; we only use the definition \eqref{eq:K-meets}. For a graph \(H\in\{G,\Sq\}\), points \(a,b\in\R^2\) and \(\rho>0\) put
\[
 Y^H_\delta(a,b;\rho):=\phi_{\delta H}\bigl[\text{some open cluster contains a vertex of }B_\rho(a)\text{ and a vertex of }B_\rho(b)\bigr].
\]

\subsection{The Camia--Newman distance}\label{sec:CN}

For loops \(\gamma,\gamma'\colon S^1\to\C\) let \(d(\gamma,\gamma')=\inf_\varphi\|\gamma\circ\varphi-\gamma'\|_\infty\) over orientation-preserving homeomorphisms \(\varphi\) of \(S^1\), and let \(\du(\gamma,\gamma')\) be the same infimum over all homeomorphisms. For two families \(F,F'\) of loops, \(\dCN(F,F')\le\eps\) means that every \(\gamma\in F\) with \(\|\gamma\|_\infty\le1/\eps\) has some \(\gamma'\in F'\) with \(d(\gamma,\gamma')<\eps\), and vice versa; \(\du_{\rm CN}\) is defined in the same way with \(\du\). For laws \(\mu,\mu'\) of loop configurations,
\[
 \dCN(\mu,\mu'):=\inf\bigl\{\eps>0:\ \text{there is a coupling }P\text{ of }\mu,\mu'\text{ with }P[\dCN(\omega,\omega')>\eps]<\eps\bigr\}
\]
\cite[p.~3]{hm}. If \(\eps\) belongs to the set in braces, so does every \(\eps'>\eps\). Hence for every \(\eps>\dCN(\mu,\mu')\) there is a coupling with \(P[\dCN(\omega,\omega')>\eps]<\eps\); we use this with \(\eps=2\delta^c\) in (H1), since the infimum need not be attained.

We use three elementary facts. First, \(\dH(\gamma,\gamma')\le\du(\gamma,\gamma')\le d(\gamma,\gamma')\), where \(\dH\) is the Hausdorff distance between the traces. Second, if \(\du(\gamma,\gamma')<\eta\) and \(\dist(z,\gamma)>\eta\), then the straight-line homotopy between \(\gamma\circ\varphi\) and \(\gamma'\) avoids \(z\), so the winding numbers satisfy \(\ind(\gamma',z)=\pm\ind(\gamma,z)\), with the sign \(+\) if \(d(\gamma,\gamma')<\eta\). In particular, for Jordan curves, \(z\in\Int\gamma\) if and only if \(z\in\Int\gamma'\). Third, if \(d(\gamma,\gamma')<\eta\) for Jordan curves and some \(z\in\Int\gamma\) has \(\dist(z,\gamma)>\eta\), then \(\gamma\) and \(\gamma'\) have the same orientation.

\subsection{The full-plane CLE\texorpdfstring{\(_4\)}{4} two-ball functional}

\(\Gamma\) denotes the full-plane nested CLE\(_4\) (Section~\ref{sec:cle}); its loops are disjoint Jordan curves, and the parent--child graph is a tree with exactly two proper two-colourings (Lemma~\ref{lem:tree}). We call the two colour classes of this bipartition the \emph{colour classes}. For \(a\ne b\) and \(0<\rho<|a-b|/2\), let \(N_\rho(a,b)\) be the number of colour classes containing a loop \(L\) such that \(K(L)\) meets \(B_\rho(a)\) and \(B_\rho(b)\), and
\begin{equation}\label{eq:Y}
 Y(a,b;\rho):=\tfrac12\,\E[N_\rho(a,b)].
\end{equation}
This is the CLE\(_4\) case of the two-ball functional of \cite[Section~3]{p1}. A loop \(L\) for which \(K(L)\) meets both discs is called \emph{good}.

\subsection{Statements from our earlier papers}\label{sec:own}

We use the following statements of \cite{p1,p2}, where they are proved on \(\Z^2\) in lattice units.

\begin{itemize}
\item \cite[Lemma~A.1]{p1}, one-arm ratio mixing: given a primal arm from a set \(B\subset\Lambda_u\) to a target outside \(\Lambda_v\), with arbitrary boundary condition and configuration outside \(\Lambda_v\), the conditional law of the edges of \(\Lambda_u\) is determined up to a factor \(1\pm C(u/v)^c\); there is a limit law as \(v\to\infty\), and the comparison holds in infinite volume for targets that are unions of outside clusters. Its proof uses FKG, SMP, CBC, the box-crossing estimate \cite[Theorem~2.1]{dm}, \cite[Proposition~2.9]{dm}, finite energy at bounded scales, and the DLR property and absence of infinite clusters in infinite volume. We rerun this proof on \(G\) (Proposition~\ref{prop:R}).
\item \cite[Lemma~3.2]{p1}, replacement of discs by points through the local factor; we rerun its proof on \(G\) for two points (Proposition~\ref{prop:factor}).
\item \cite[Section~2 and proof of Theorem~3.1]{p1}, passage of disc events to the CLE limit by matching and truncation, for \(1\le q<4\); we follow its scheme with a different matching input (Propositions~\ref{prop:SS} and~\ref{prop:C}).
\item \cite[Lemma~A.1]{p2}: for \(1\le q\le4\) there are \(c,C>0\) such that for every \(z\in\R^2\), \(\rho\ge1\) and \(k\ge1\) the number \(X\) of distinct loops meeting both \(B_\rho(z)\) and \(\C\setminus B_{2\rho}(z)\) satisfies
\[
 \PP\bigl(X\ge k\mid\text{edges outside }B_{2\rho}(z)\setminus B_\rho(z)\bigr)\le Ce^{-ck\log k},
\]
for any random-cluster law on a graph containing \(B_{2\rho}(z)\) and any boundary condition.
\item \cite[Corollary~A.2]{p2}: for \(0<\eta\le1\) and \(r\ge16/\eta\), the number \(Y\) of loops of diameter at least \(\eta r\) meeting \(B_r(z)\) satisfies \(\PP(Y\ge k\mid\text{edges outside }B_{2r}(z))\le C_\eta e^{-c_\eta k\log k}\).
\end{itemize}
By the last paragraph of the previous subsection both statements of \cite{p2} hold on \(\Sq\) with changed constants, for \(\rho\ge\sqrt2\) and \(r\ge16\sqrt2/\eta\), and they hold for \(\phi_{\Sq}\), which is a mixture of finite-volume random-cluster laws given the outside of the relevant disc (DLR). Under \(\phi_{\Sq}\) their conditioning can be averaged out, and the first gives
\begin{equation}\label{eq:EX}
 \E_{\phi_{\Sq}}[X]\le C_T<\infty\qquad\text{uniformly in }z\text{ and }\rho\ge\sqrt2.
\end{equation}

\section{Lattice estimates on \texorpdfstring{\(G\)}{G}}\label{sec:lattice}

In this section \(1\le q\le4\), \(G\) has mesh one, and constants depend only on \((G,q)\) unless stated otherwise.

\subsection{Box crossings}

For a rectangle \(Q\), an open crossing of \(Q\) between two opposite sides is a path of open edges, each edge seen as a segment, whose intersection with \(Q\) contains a curve joining these sides; this is the convention of \cite[Theorem~1.1]{dlm}.

\begin{proposition}[Box crossings]\label{prop:rsw}
For every \(\varrho>0\) there are \(c=c(\varrho)\in(0,\frac12)\) and \(n_1=n_1(\varrho)\) such that the following holds for \(n\ge n_1\) and \(z\in\R^2\). Let \(Q:=z+[-\varrho n,\varrho n]\times[-n,n]\) or its image under the quarter-turn about \(z\), and \(Q^+:=z+[-(\varrho+2)n,(\varrho+2)n]\times[-3n,3n]\), turned with \(Q\). Let \(\mathcal C(Q)\) be the event of an open crossing of \(Q\) between its two sides of length \(2n\). For every finite subgraph \(H\) with \(V(H)\supset\Lambda(Q^+)\), the set of vertices in \(Q^+\), every boundary condition \(\xi\) and every configuration \(\omega_{\rm out}\) of \(E(H)\setminus E(\Lambda(Q^+))\),
\[
 c\le\phi^\xi_H[\mathcal C(Q)\mid\omega_{\rm out}]\le1-c .
\]
\end{proposition}

\begin{proof}
The quarter-turn of \(G\) is again a bi-periodic isoradial graph, so it suffices to treat horizontal \(Q\). Let \(F\) be a fundamental domain of \(T\) containing \(0\) and \(D:=\diam F\). Translating by some \(t\in T\), an automorphism of \(G\) that preserves the weights, we may assume \(|z|\le D\). By SMP the conditional law of the edges of \(\Lambda(Q^+)\) is a random-cluster measure on \(\Lambda(Q^+)\) with some boundary condition, and the same holds for any subgraph of it. Duminil-Copin, Li and Manolescu prove that for every \(\varrho'>0\) there is \(c(\varrho')>0\) with
\[
 c(\varrho')\le\phi^{\xi}_{R}[\mathcal C_h(\varrho' n',n')]\le1-c(\varrho')\qquad\text{for all }n'\ge1\text{ and all }\xi,
\]
where \(R=[-(\varrho'+1)n',(\varrho'+1)n']\times[-2n',2n']\) and \(\mathcal C_h(\varrho'n',n')\) is the horizontal crossing of \([-\varrho'n',\varrho'n']\times[-n',n']\) \cite[Theorem~1.1 and (1.3)]{dlm}. Put \(n':=n-D\), \(\varrho':=\varrho+\frac12\), and \(n'':=n+D\), \(\varrho'':=\varrho/2\). For \(n\ge n_1\), a horizontal crossing of \([-\varrho'n',\varrho'n']\times[-n',n']\) contains one of \(Q\), and a crossing of \(Q\) contains one of \([-\varrho''n'',\varrho''n'']\times[-n'',n'']\); both buffered boxes \(R\) lie in \(Q^+\). Monotonicity of the crossing events under these inclusions and the two-sided bound above, applied with the fixed aspect ratios \(\varrho'\) and \(\varrho''\), give the claim with \(c:=\min(c(\varrho'),c(\varrho''))\).
\end{proof}

By planar duality, if \(Q\) has no open crossing between its long sides, the dual configuration has an open crossing between its short sides within distance \(2\) of \(Q\). We use the following consequences; \(c_0,s_0,c_1\) are fixed from now on.

\begin{corollary}\label{cor:rsw}
\begin{enumerate}
\item[(a)] \emph{Circuits.} For \(\lambda\in(1,4]\) there are \(c_0(\lambda)>0\) and \(s_0(\lambda)\ge1\) such that for \(s\ge s_0(\lambda)\) and \(z\in\R^2\) the following holds. Let \(A:=E(\Lambda_{\lambda s}(z))\setminus E(\Lambda_s(z))\), \(m:=(1+\lambda)s/2\), \(w:=(\lambda-1)s/8\), and let \(\mathrm{Band}\) be the region between the squares \(z+[-m-w,m+w]^2\) and \(z+[-m+w,m-w]^2\). For every finite \(H\) with \(V(H)\supset\Lambda_{\lambda s}(z)\), every boundary condition and every configuration of \(E(H)\setminus A\), the conditional probability that \(A\) contains an open circuit surrounding \(\Lambda_s(z)\) inside \(\mathrm{Band}\) is at least \(c_0(\lambda)\), and so is the conditional probability of a dual-open circuit of duals of edges of \(A\) surrounding \(\Lambda_s(z)\) inside \(\mathrm{Band}\).
\item[(b)] \emph{Radial crossings.} For \(a\ge s_0(4)\) and \(z\in\R^2\), conditionally on every configuration of the edges outside the rectangle \(z+[\frac98a,\frac{51}8a]\times[-\frac3{16}a,\frac3{16}a]\), the probability of an open path inside \(z+[\frac54a,\frac{25}4a]\times[-\frac1{16}a,\frac1{16}a]\) from its left side to its right side is at least \(c_0(4)\).
\item[(c)] \emph{Arm bound.} Let \(c_1:=-\log_4(1-c_0(4))\). For \(s_0(4)\le r\), \(R\ge4r\) and \(z\in\R^2\), conditionally on every configuration of the edges outside \(E(\Lambda_R(z))\setminus E(\Lambda_r(z))\) (in any finite \(H\supset\Lambda_R(z)\) with any boundary condition), the probability of an open path from \(\Lambda_r(z)\) to \(V\setminus\Lambda_R(z)\) is at most \((1-c_0(4))^{-1}(r/R)^{c_1}\), and the same holds for dual-open paths.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Let \(n:=w/16\). Cover the boundary of the square \(z+[-m,m]^2\) by a number, bounded in terms of \(\lambda\), of rectangles centred on it, each a translate of \([-2n,2n]\times[-n,n]\) or of its quarter-turn, with long sides along the square, consecutive ones overlapping in a region containing a square of side \(2n\), and with squares of side \(2n\) at the four corners. Long-way crossings of all rectangles, together with crossings of the overlap and corner squares in the transverse direction, contain a circuit surrounding \(\Lambda_s(z)\) within distance \(2n+2\) of the square, hence inside \(\mathrm{Band}\). The boxes \(Q^+\) of Proposition~\ref{prop:rsw} for these rectangles and squares, in either crossing direction, have half-sides at most \(6n<w/2\), so they lie in \(\mathrm{Band}\) and use only vertices of \(\Lambda_{\lambda s}(z)\setminus\Lambda_s(z)\) for \(s\) large. The conditional law of the edges of \(A\) is a random-cluster measure with some boundary condition, hence positively associated. Proposition~\ref{prop:rsw} bounds each crossing probability below, FKG glues them, and \(c_0(\lambda)\) is a power of the constants of Proposition~\ref{prop:rsw}. For the dual circuit, the dual crossing of each rectangle between its short sides has probability at least \(c\) because the primal crossing between its long sides, a crossing of the quarter-turned rectangle of aspect ratio \(1/2\), has probability at most \(1-c\); FKG for decreasing events glues them.

(b) This is Proposition~\ref{prop:rsw} for the rectangle \(z+[\frac54a,\frac{25}4a]\times[-\frac1{16}a,\frac1{16}a]\), with \(\varrho=40\) and \(n=a/16\); its box \(Q^+\) is \(z+[\frac98a,\frac{51}8a]\times[-\frac3{16}a,\frac3{16}a]\).

(c) Put \(J:=\lfloor\log_4(R/r)\rfloor\). An open path from \(\Lambda_r(z)\) to \(V\setminus\Lambda_R(z)\) crosses the band of each annulus \(\Lambda_{4^{j+1}r}(z)\setminus\Lambda_{4^jr}(z)\), \(0\le j<J\), and cannot cross a dual-open circuit there. These annuli use disjoint edge sets, so by (a) with \(\lambda=4\) and successive conditioning the probability is at most \((1-c_0(4))^J\le(1-c_0(4))^{-1}(r/R)^{c_1}\). Dual paths are blocked by primal circuits in the same way.
\end{proof}

\subsection{Mixing with boundary conditions}

The following is \cite[Proposition~2.9]{dm}, proved there on \(\Z^2\); we rerun its proof on \(G\) at the critical weights.

\begin{proposition}[Mixing]\label{prop:mix}
There are \(c_{\rm mix},K_0,r_0>0\) such that for \(r\ge r_0\), \(R\ge K_0r\), \(x\in\R^2\), every finite \(H\) with \(V(H)\supset\Lambda_R(x)\), every event \(A\) depending only on \(E(\Lambda_r(x))\) and every two boundary conditions \(\xi,\psi\) on \(\partial H\),
\[
 \bigl|\phi^\psi_H[A]-\phi^\xi_H[A]\bigr|\le(r/R)^{c_{\rm mix}}\,\phi^\psi_H[A].
\]
\end{proposition}

\begin{proof}
We follow \cite[pp.~20--21]{dm}. There, the reduction ``by duality, it suffices to prove the statement for \(p\le p_c\)'' and the monotonicity in \(p\) serve to handle non-critical parameters; at the critical isoradial weights both are void. Write \(\Lambda_n=\Lambda_n(x)\) and \(\rho:=\sqrt{rR}\), and let \(\eps_1:=(1-c_0(4))^{-1}(r/(\rho-2))^{c_1}\) and \(\eps_2:=(1-c_0(4))^{-1}(\rho/(R-2))^{c_1}\) be the bounds of Corollary~\ref{cor:rsw}(c) for the annuli \(\Lambda_{\rho-2}\setminus\Lambda_r\) and \(\Lambda_{R-2}\setminus\Lambda_\rho\).

\emph{Step 1.} Let \(\Omega\) be a subgraph of \(H\) with \(V(\Omega)\supset\Lambda_\rho\) and \(\psi'\) a boundary condition on \(\partial\Omega\). The decision tree of \cite[Example~2, p.~19]{dm}, which explores the clusters of \(\partial\Omega\) in the larger configuration, gives an increasing coupling \((\omega,\omega')\) of \(\phi^0_\Omega\) and \(\phi^{\psi'}_\Omega\) in which \(\omega\) and \(\omega'\) differ only on edges connected to \(\partial\Omega\) in \(\omega'\); this property does not depend on the graph. If \(\omega'\in A\) and \(\omega\notin A\), they differ on an edge of \(E(\Lambda_r)\), so \(\Lambda_r\lra\partial\Omega\) in \(\omega'\). By SMP and CBC, given \(\omega'|_{E(\Lambda_r)}\) the outside is dominated by the measure wired on \(\partial\Lambda_r\cup\partial\Omega\), and \(\partial\Omega\cap\Lambda_{\rho-2}=\varnothing\) by \eqref{eq:boundary-margin}. Corollary~\ref{cor:rsw}(c) gives \(\phi^{\psi'}_\Omega[A]-\phi^0_\Omega[A]\le\eps_1\,\phi^{\psi'}_\Omega[A]\), that is,
\begin{equation}\label{eq:mix-27}
 \phi^{\psi'}_\Omega[A]\le\phi^0_\Omega[A]/(1-\eps_1).
\end{equation}
\emph{Step 2.} Applying \eqref{eq:mix-27} with \(\Omega=H\) gives \(\phi^\psi_H[A]\le\phi^0_H[A]/(1-\eps_1)\). For a fixed \(\Omega\) as in Step~1, SMP writes \(\phi^0_H[A]\) as an average of \(\phi^{\psi'}_\Omega[A]\) over induced boundary conditions \(\psi'\), so \(\phi^0_H[A]\le\phi^0_\Omega[A]/(1-\eps_1)\).

\emph{Step 3.} Let \(\Omega(\omega)\) be the subgraph of \(H\) induced by the vertices that are not joined, by an open path of \(H\) with the identifications of \(\psi\), to \(V(H)\setminus\Lambda_{R-2}\). It is contained in \(\Lambda_{R-2}\), hence disjoint from \(\partial H\) by \eqref{eq:boundary-margin}, and the edges from it to the rest of \(H\) are closed. The event \(\{\Omega(\omega)=\Omega\}\) depends only on the edges outside \(E(\Omega)\), so by SMP the law of \(E(\Omega)\) given it is \(\phi^0_\Omega\). On the event \(\{\Lambda_\rho\nlra V(H)\setminus\Lambda_{R-2}\}\) we have \(\Omega(\omega)\supset\Lambda_\rho\), and this event has probability at least \(1-\eps_2\) by Corollary~\ref{cor:rsw}(c). With Step~2,
\[
 \phi^\psi_H[A]\ge\sum_{\Omega\supset\Lambda_\rho}\phi^0_\Omega[A]\,\phi^\psi_H[\Omega(\omega)=\Omega]\ge(1-\eps_1)(1-\eps_2)\,\phi^0_H[A].
\]
(This replaces the set ``not connected to \(\Z^2\setminus\Lambda_{R-1}\)'' of \cite{dm}: on \(G\), \(\partial H\) may meet \(\Lambda_{R-1}\setminus\Lambda_{R-2}\), whereas \(V(H)\setminus\Lambda_{R-2}\supset\partial H\).)

\emph{Step 4.} Steps~2 and~3 give \(|\phi^\psi_H[A]-\phi^0_H[A]|\le\eps_3\phi^0_H[A]\) with \(\eps_3\le C(r/R)^{c_1/2}\). Applying this to \(\psi\) and \(\xi\) and using the triangle inequality, \(|\phi^\psi_H[A]-\phi^\xi_H[A]|\le2\eps_3(1-\eps_3)^{-1}\phi^\psi_H[A]\), which is at most \((r/R)^{c_{\rm mix}}\phi^\psi_H[A]\) for \(R/r\ge K_0\) and a suitable \(c_{\rm mix}>0\).
\end{proof}

\subsection{Ratio mixing under a one-arm conditioning}

\begin{definition}[Primal data]\label{def:data}
Let \(x\in\R^2\) and \(b>0\). A \emph{primal datum at scale \(b\) around \(x\)} is \(\Theta=(H,\xi,\mathcal T,\omega_{\rm out})\) with \(H\) a finite subgraph of \(G\) with \(V(H)\supset\Lambda_b(x)\), \(\xi\) a boundary condition on \(\partial H\), a non-empty target \(\mathcal T\subset V(H)\setminus\Lambda_b(x)\), and \(\omega_{\rm out}\) a configuration of \(E(H)\setminus E(\Lambda_b(x))\). For a non-empty \(B\subset\Lambda_b(x)\) with \(\phi^\xi_H[B\lra\mathcal T\mid\omega_{\rm out}]>0\) we put
\[
 P_\Theta:=\phi^\xi_H[\,\cdot\mid\omega_{\rm out},\ B\lra\mathcal T\,]\ \text{restricted to }E(\Lambda_b(x)),
\]
where connections use the identifications of \(\xi\). By SMP, for \(a<b\) the restriction of \(P_\Theta\) to \(E(\Lambda_a(x))\) is a mixture of laws \(P_{\Theta'}\) over data \(\Theta'=(H,\xi,\mathcal T,\omega_{\rm out}\cup\kappa)\) at scale \(a\), \(\kappa\) ranging over configurations of \(E(\Lambda_b(x))\setminus E(\Lambda_a(x))\) (the restriction property).
\end{definition}

\begin{proposition}[One-arm ratio mixing on \(G\)]\label{prop:R}
There are \(K\ge8\), \(u_0\ge1\) and \(C,c>0\) such that the following holds for every \(x\in\R^2\), \(u\ge u_0\), non-empty \(B\subset\Lambda_u(x)\) and \(X\colon\{0,1\}^{E(\Lambda_u(x))}\to[0,\infty)\).
\begin{enumerate}
\item[(i)] For \(v'\ge v\ge Ku\) and primal data \(\Theta\), \(\Theta'\) at scales \(v\), \(v'\) around \(x\): \(|P_\Theta[X]-P_{\Theta'}[X]|\le C(u/v)^cP_{\Theta'}[X]\).
\item[(ii)] As \(v\to\infty\), \(P_\Theta\) converges, uniformly over data at scale \(v\) around \(x\), to a law \(P^B_{\infty,x}\) on cylinder events, and \(|P_\Theta[X]-P^B_{\infty,x}[X]|\le C(u/v)^cP^B_{\infty,x}[X]\) for \(\Theta\) at scale \(v\ge Ku\).
\item[(iii)] Let \(v-2\ge Ku\) and let \(\omega_{\rm out}\) be the configuration of \(E\setminus E(\Lambda_v(x))\). Let \(\mathcal T=\mathcal T(\omega_{\rm out})\) be a measurable union of clusters of the graph \((V,\text{open edges of }\omega_{\rm out})\), contained in \(V\setminus\Lambda_{v-2}(x)\), or a fixed set of vertices outside \(\Lambda_v(x)\). Then
\[
 \phi_G\bigl[X\,\one\{B\lra\mathcal T\}\bigr]=(1+\eta)\,P^B_{\infty,x}[X]\,\phi_G[B\lra\mathcal T]\qquad\text{with }|\eta|\le C(u/v)^c.
\]
\item[(iv)] For \(a\ge u\), \(P^B_{\infty,x}\) gives positive probability to the event that all edges of \(E(\Lambda_a(x))\) are open.
\end{enumerate}
\end{proposition}

\begin{proof}
On \(\Z^2\) this is \cite[Lemma~A.1]{p1}. Its proof is a sequence of five steps, each of which uses only FKG, SMP, CBC, planarity, box crossings and mixing. We go through the steps and give the changes needed on \(G\); everything not mentioned is unchanged. Fix \(x\) and write \(\Lambda_n=\Lambda_n(x)\). Let \(K:=\max(8,K_0)\), with \(K_0\) enlarged so that the error in Proposition~\ref{prop:mix} is at most \(\frac12\) when \(R/r\ge K_0\), and choose \(u_0\ge4\) larger than \(r_0\) and than the thresholds of Corollary~\ref{cor:rsw} at all scales used below. Since all scales are at least \(u_0\), the finite-energy arguments of \cite{p1} at bounded scales and all integer parts are dropped.

\emph{Step 1: arm sandwich} \cite[(A.1)]{p1}. For \(a\ge u_0\), \(b\ge Ka\), \(B\subset\Lambda_a\), a datum \(\Theta\) at scale \(b\) and a configuration \(\omega_{\rm in}\) of \(E(\Lambda_a)\), put
\begin{align*}
 p(\omega_{\rm in},\Theta)&:=\phi^\xi_H[B\lra\mathcal T\mid\omega_{\rm in},\omega_{\rm out}],\qquad
 f(\omega_{\rm in}):=\phi^1_{\Lambda_{4a}}\bigl[B\lra\partial\Lambda_{2a}\text{ in }\Lambda_{2a}\bigm|\omega_{\rm in}\bigr],\\
 g(\Theta)&:=\phi^\xi_H\bigl[\mathcal T\lra\partial\Lambda_{4a}\text{ off }E(\Lambda_{4a})\bigm|\omega_{\rm out},\ E(\Lambda_a)\text{ all open}\bigr].
\end{align*}
Then \(c_Sf(\omega_{\rm in})g(\Theta)\le p(\omega_{\rm in},\Theta)\le f(\omega_{\rm in})g(\Theta)\). The upper bound is unchanged. For the lower bound, the open circuits in \(\Lambda_{2a}\setminus\Lambda_{3a/2}\), \(\Lambda_{6a}\setminus\Lambda_{4a}\), \(\Lambda_{4a}\setminus\Lambda_{3a}\) and \(\Lambda_{3a}\setminus\Lambda_{2a}\) come from Corollary~\ref{cor:rsw}(a) with \((s,\lambda)=(\frac32a,\frac43)\), \((4a,\frac32)\), \((3a,\frac43)\) and \((2a,\frac32)\), and the crossing from \(\Lambda_{3a/2}\) to the outside of \(\Lambda_{6a}\) is replaced by the radial crossing of Corollary~\ref{cor:rsw}(b), which starts inside the inner circuit and ends outside the outer one. All boxes involved avoid \(E(\Lambda_a)\) and lie in \(\Lambda_{7a}\subset\Lambda_{b-2}\). A vertex strictly enclosed by a circuit \(\gamma\) has all its \(G\)-neighbours enclosed by or on \(\gamma\), since edges are straight segments and cannot cross \(\gamma\); hence a vertex enclosed by a circuit whose vertices lie in \(x+[-2a,2a]^2\) is not in \(\partial\Lambda_{2a}\), and an open path from \(B\) to \(\partial\Lambda_{2a}\) meets the inner circuit. So the five gluing events and the two pieces of the arm combine as on \(\Z^2\), and \(c_S=c_0^5\) with \(c_0=\min(c_0(\frac43),c_0(\frac32),c_0(4))\).

\emph{Step 2: marginal comparison} (second paragraph of the proof of \cite[Lemma~A.1]{p1}). With \(m(\omega_{\rm in}):=\phi^1_{\Lambda_{Ka}}[\omega_{\rm in}]\) and \(Q^*_a[\omega_{\rm in}]:=m(\omega_{\rm in})f(\omega_{\rm in})/\sum m f\), a law depending only on \((a,B)\), there are \(0<c_Q\le C_Q\) with \(c_QQ^*_a\le P_\Theta|_{E(\Lambda_a)}\le C_QQ^*_a\) for every datum at scale \(b\ge Ka\). The two uses of \cite[Proposition~2.9]{dm}, with \((H,r,R)=(\Lambda_b,a,b)\) after SMP and \((\Lambda_{Ka},a,Ka)\), are replaced by Proposition~\ref{prop:mix}.

\emph{Step 3: one coupling step.} At scale \(b\), put \(a:=b/K\) and \(b_1:=a/2\) (real numbers), and let \(\mathcal D\) be the event that the edges of \(E(\Lambda_a)\setminus E(\Lambda_{b_1})\) contain an open circuit surrounding \(\Lambda_{b_1}\) with all its vertices in \(\Lambda_a\setminus\Lambda_{b_1}\). Given \(\omega_{\rm out}\), the conditioning event \(\{B\lra\mathcal T\}\) is increasing, so FKG and Corollary~\ref{cor:rsw}(a) at \((s,\lambda)=(b_1,2)\) give \(P_\Theta[\mathcal D]\ge c_0(2)\); the annulus is at distance at least \((K-1)a\) from \(\partial H\). The coupling of the annulus configurations under two data then succeeds with probability at least \(c_QC_Q^{-1}c_0(2)\), as on \(\Z^2\).

\emph{Step 4: coalescence.} On \(\mathcal D\) let \(\gamma\) be the outermost such circuit and \(G_1\) the subgraph formed by \(\gamma\) and the vertices and edges it encloses. Every \(G\)-neighbour of a vertex enclosed by \(\gamma\) is enclosed by or on \(\gamma\), so \(\partial G_1\subset V(\gamma)\); \(G_1\supset\Lambda_{b_1}\) and \(V(\gamma)\cap\Lambda_{b_1}=\varnothing\) by the choice of \(\mathcal D\); and \(E(G_1)\subset E(\Lambda_a)\), since the enclosed region lies in \(\conv\gamma\subset x+[-a,a]^2\). The identifications of \(\xi\) act on \(\partial H\), which is disjoint from \(\Lambda_{b-2}\supset\Lambda_a\) by \eqref{eq:boundary-margin}. With these facts, the reduction of both data to the common datum \((G_1,\text{wired},V(\gamma),\cdot)\) is planar and graph-free, as on \(\Z^2\).

\emph{Step 5: iteration and last scale.} The scales are \(b_j:=v/(2K)^j\) with \(J:=\lfloor\log_{2K}(v/(Ku))\rfloor\), so that \(b_J\ge Ku\) without rounding. The failure probability after \(J\) steps is at most \((1-c_QC_Q^{-1}c_0(2))^J\le C(u/v)^c\), and Step~2 at \((u,b_J)\) converts the coupling into the relative bound (i). The Cauchy property in \(v\) gives (ii).

\emph{Infinite volume.} Under \(\phi_G\), given \(\omega_{\rm out}\), the configuration of \(E(\Lambda_v)\) has the law \(\phi^{\zeta}_{\Lambda_v}\) with \(\zeta\) the partition of \(\partial\Lambda_v\) induced by the \(\omega_{\rm out}\)-clusters (DLR and no infinite cluster, Section~\ref{sec:setting}). For a target \(\mathcal T\) as in (iii), a path from \(B\) to \(\mathcal T\) uses only \(\omega_{\rm out}\)-edges after its last edge in \(E(\Lambda_v)\), so its last vertex in \(\Lambda_v\) lies in \(\mathcal T\). Hence, given \(\omega_{\rm out}\), \(\{B\lra\mathcal T\}=\{B\lra\mathcal T_\partial\text{ in }(\Lambda_v,\zeta)\}\) with \(\mathcal T_\partial:=\mathcal T\cap\Lambda_v\subset\Lambda_v\setminus\Lambda_{v-2}\). The conditional law of \(E(\Lambda_{v-2})\) is therefore a mixture of laws \(P_{\Theta}\) over primal data at scale \(v-2\ge Ku\), and (ii) applies to each; multiplying by \(\phi_G[B\lra\mathcal T\mid\omega_{\rm out}]\) and integrating gives (iii). A fixed target outside \(\Lambda_v\) may be replaced by the union of the \(\omega_{\rm out}\)-clusters that meet it, which defines the same event and is a target of the first kind. The limit \(P^B_{\infty,x}\) is taken around \(x\) itself, so no translation invariance is used. This is the infinite-volume clause of \cite[Lemma~A.1]{p1} with \(\Lambda_{v-1}\) replaced by \(\Lambda_{v-2}\).

(iv) By Step~2 and (ii), \(P^B_{\infty,x}|_{E(\Lambda_a)}\ge c_QQ^*_a\). The all-open configuration of \(E(\Lambda_a)\) has \(m>0\), and \(f>0\) there: the component of a vertex of \(B\) in the subgraph \(\Lambda_{2a}\) contains a vertex with a neighbour outside \(\Lambda_{2a}\), since \(G\) is infinite and connected, and the open path to it has positive probability.
\end{proof}

\subsection{Factorization through the local factor}

For a vertex \(v\) of \(\delta G\), \(\rho>0\) and \(d_0\in(0,1]\) put \(\rho':=\rho^{2/3}d_0^{1/3}\) and
\begin{equation}\label{eq:theta}
 \theta_\delta(v,\rho):=P^{D(v,\rho)}_{\infty,v}\bigl[v\lra\partial\Lambda_{\rho'}(v)\text{ by a path of }E(\Lambda_{\rho'}(v))\bigr],
\end{equation}
where \(P^{D(v,\rho)}_{\infty,v}\) is the law of Proposition~\ref{prop:R}(ii) on \(\delta G\) (that is, on \(G\) scaled by \(N:=1/\delta\), with \(B=D(Nv,\rho N)\) and \(x=Nv\)). The dependence on \(d_0\) is through \(\rho'\) and is suppressed.

\begin{proposition}[Factorization]\label{prop:factor}
There are \(C,c>0\) such that the following holds. Let \(d_0\in(0,1]\) and \(\rho>0\) with \((\rho/d_0)^{1/3}\le1/(2K)\) and \(\delta\le\rho/u_0\), and let \(v,w\) be vertices of \(\delta G\) with \(|v-w|\ge4d_0\). Then
\[
 \phi^\delta[v\lra w]=(1+\eps_1)\,\theta_\delta(v,\rho)\,\theta_\delta(w,\rho)\,Y^G_\delta(v,w;\rho),\qquad|\eps_1|\le C(\rho/d_0)^c .
\]
Moreover \(\theta_\delta(v,\rho)>0\), and \(\theta_\delta(v+\delta t,\rho)=\theta_\delta(v,\rho)\) for every \(t\in T\).
\end{proposition}

\begin{proof}
This is \cite[Lemma~3.2]{p1} for the single block \(\{1,2\}\), on \(G\). Scale by \(N:=1/\delta\) and write \(x_1:=Nv\), \(x_2:=Nw\), \(D_k:=D(x_k,\rho N)\), and \(u:=\rho N\le u':=\rho'N\le V:=d_1N\le d_0N\) with \(d_1:=\rho^{1/3}d_0^{2/3}\). Then \(u\ge u_0\), and \(V-2\ge Ku'\) because \(u'/V=(\rho/d_0)^{1/3}\le1/(2K)\) and \(V\ge u\ge u_0\ge4\). Consider the events
\[
 H_0:=\{D_1\lra D_2\},\qquad H_1:=\{x_1\lra D_2\},\qquad H_2:=\{x_1\lra x_2\},
\]
so that \(\phi_G[H_0]=Y^G_\delta(v,w;\rho)\) and \(\phi_G[H_2]=\phi^\delta[v\lra w]\). Fix \(k\in\{1,2\}\), let \(x:=x_k\), let \(\omega_{\rm out}\) be the configuration of the edges outside \(E(\Lambda_V(x))\), and let \(\mathcal T\) be the union of the \(\omega_{\rm out}\)-clusters that meet \(D_2\) (if \(k=1\)) or contain \(x_1\) (if \(k=2\)). Since \(|x_1-x_2|\ge4d_0N\), the far requirement (\(D_2\), respectively \(x_1\)) lies outside \(\Lambda_{d_0N}(x)\); an \(\omega_{\rm out}\)-cluster other than a single vertex avoids \(\Lambda_{V-2}(x)\), whose vertices have all their edges in \(E(\Lambda_V(x))\). So \(\mathcal T\subset V\setminus\Lambda_{V-2}(x)\), and
\[
 H_{k-1}=\{D_k\lra\mathcal T\},\qquad H_k=\{x\lra\mathcal T\},
\]
because \(\mathcal T\) consists of the far requirement and vertices joined to it outside \(E(\Lambda_V(x))\). (In \cite[Lemma~3.2]{p1} an additional loss occurs when a block has several far requirements; with one block of two points it does not occur.)

\emph{Replacing the point by the disc.} Let \(X_x:=\{x\lra\partial\Lambda_{u'}(x)\text{ by a path of }E(\Lambda_{u'}(x))\}\). A path from \(x\) to \(\mathcal T\) leaves \(\Lambda_{u'}(x)\), and its part up to its first vertex of \(\partial\Lambda_{u'}(x)\) uses edges of \(E(\Lambda_{u'}(x))\); also \(x\in D_k\). So \(H_k\subset X_x\cap H_{k-1}\). On \((X_x\cap H_{k-1})\setminus H_k\) the cluster of \(x\) and a different cluster, joining \(D_k\subset\Lambda_u(x)\) to \(\mathcal T\), both cross the annulus between \(\Lambda_{2u}(x)\) and \(\Lambda_{u'/2}(x)\). Two crossings of an annulus that lie in distinct clusters are separated by a dual-open crossing of it (planar duality between \(G\) and \(G^*\)). This dual event is decreasing and \(X_x\cap H_{k-1}\) is increasing, so by FKG and Corollary~\ref{cor:rsw}(c), with \(u'/u=(d_0/\rho)^{1/3}\ge2K\ge16\),
\[
 \phi_G[H_k]\in\bigl[1-C(\rho/d_0)^{c_1/3},\,1\bigr]\cdot\phi_G[X_x\cap H_{k-1}].
\]
\emph{Ratio mixing.} \(X_x\) depends only on \(E(\Lambda_{u'}(x))\), \(D_k\subset\Lambda_{u'}(x)\) and \(V-2\ge Ku'\). Proposition~\ref{prop:R}(iii) with \(B=D_k\), scales \((u',V)\) and the target \(\mathcal T\) gives
\[
 \phi_G[X_x\cap H_{k-1}]=\bigl(1+O((u'/V)^c)\bigr)\,P^{D_k}_{\infty,x}[X_x]\,\phi_G[H_{k-1}],
\]
and \(P^{D_k}_{\infty,x}[X_x]=\theta_\delta(x_k/N,\rho)\) by \eqref{eq:theta}. Since \(\rho/\rho'=\rho'/d_1=(\rho/d_0)^{1/3}\), the two steps give \(\phi_G[H_k]=(1+O((\rho/d_0)^{c/3}))\,\theta_\delta(x_k/N,\rho)\,\phi_G[H_{k-1}]\) for \(k=1,2\), and multiplying proves the factorization.

Positivity: by Proposition~\ref{prop:R}(iv) the law \(P^{D_k}_{\infty,x}\) charges the all-open configuration of \(E(\Lambda_{u'}(x))\), on which \(X_x\) holds, because the component of \(x\) in the subgraph \(\Lambda_{u'}(x)\) contains a vertex with a neighbour outside it. Periodicity: translation by \(\delta t\), \(t\in T\), is a weight-preserving automorphism of \(\delta G\). It maps primal data at scale \(n\) around \(v\) to primal data at scale \(n\) around \(v+\delta t\), the disc \(D(v,\rho)\) to \(D(v+\delta t,\rho)\), and the event in \eqref{eq:theta} to the corresponding event at \(v+\delta t\). Since \(P^{D(v,\rho)}_{\infty,v}\) is the uniform limit of \(P_\Theta\) over data at scale \(n\to\infty\) (Proposition~\ref{prop:R}(ii)), it is carried to \(P^{D(v+\delta t,\rho)}_{\infty,v+\delta t}\).
\end{proof}

\section{Lattice loops and the no-doubling estimate}\label{sec:loops}

\subsection{Loops and clusters}

The following facts on the loop representation are standard; for the square lattice they are recalled in \cite[Section~2]{p1}, and the same arguments apply on any isoradial graph.

\begin{lemma}\label{lem:L1}
Let \(H\in\{G,\Sq\}\) and let \(\omega\) be a configuration on \(\delta H\) with no infinite primal or dual cluster.
\begin{enumerate}
\item[(a)] Each loop \(\ell\in\cL(\omega)\) is the outer boundary of exactly one cluster \(C(\ell)\), primal or dual, the one adjacent to \(\ell\) on its inner side. The children of \(\ell\) are the outer loops of the clusters of the other kind that are adjacent to \(C(\ell)\) inside the bounded components of the complement of \(C(\ell)\); they have the type opposite to that of \(\ell\). If \(\ell\) and one of its children pass through a common medial vertex \(m_e\), then \(e\) is open when \(\ell\) has type~p, and \(e^*\) is open when \(\ell\) has type~d.
\item[(b)] Let \(\mathcal R(\ell):=(\Int\ell\cup\ell)\setminus\bigcup_{\ell'}\Int\ell'\), the union over the children \(\ell'\) of \(\ell\). Every vertex of \(C(\ell)\) lies in \(\mathcal R(\ell)\) and on no loop, and every point of \(\mathcal R(\ell)\) is at distance less than \(3\delta\) from a vertex of \(C(\ell)\).
\item[(c)] Let \(B=B_r(a)\) with \(r>3\delta\) and \(B^-:=B_{r-3\delta}(a)\). If \(C(\ell)\) has a vertex in \(B\), then \(K(\ell)\) meets \(B\). If \(K(\ell)\) meets \(B^-\), then \(C(\ell)\) has a vertex in \(B\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (b). The faces of the medial graph correspond to the vertices of \(\delta H^\diamond\), that is to the primal and dual vertices, and each medial edge separates the face of a primal vertex from that of a dual vertex. A loop does not cross open primal or open dual edges, so the vertices whose faces touch \(\ell\) from the inside are joined by the open edges (or open dual edges) that \(\ell\) runs along; they form the cluster \(C(\ell)\), and \(\ell\) separates it from the cluster of the other kind outside. Every vertex enclosed by \(\ell\) and not in \(C(\ell)\) lies in a bounded component of the complement of \(C(\ell)\), inside the outer loop of the cluster of the other kind adjacent to \(C(\ell)\) there; these loops are the children. So \(\mathcal R(\ell)\) is the union of the closed medial faces of the vertices of \(C(\ell)\), up to the small turns of the loops. The medial face of a vertex lies in the union of the rhombi of \(\delta H^\diamond\) that contain it, each of diameter less than \(2\delta\), which gives (b) \cite[Section~2]{p1}. At a medial vertex \(m_e\) the two strands of loops run on the two sides of the open one among \(e\) and \(e^*\). If they belong to \(\ell\) and to a child \(\ell'\), the open element lies between them, on the inner side of \(\ell\) and adjacent to it, so it belongs to \(C(\ell)\); this is the last claim of (a).

(c) A vertex \(u\in C(\ell)\cap B\) lies in \(\Int\ell\) and in no \(\Int\ell'\), so \(B\not\subset\Ext\ell\) and \(B\not\subset\Int\ell'\) for every child. Conversely, if \(K(\ell)\) meets \(B^-\), the connected set \(B^-\) either meets \(\ell\) or contains a point of \(\Int\ell\); in the second case, that point is either in \(\mathcal R(\ell)\) or in \(\Int\ell'\) for a child \(\ell'\), and then \(B^-\not\subset\Int\ell'\) forces \(B^-\) to meet \(\ell'\subset\mathcal R(\ell)\). In all cases \(B^-\) meets \(\mathcal R(\ell)\), and (b) gives a vertex of \(C(\ell)\) within \(3\delta\) of \(B^-\), hence in \(B\).
\end{proof}

\begin{lemma}\label{lem:L2}
Let \(H\in\{G,\Sq\}\) at mesh one and let \(\lambda\) be a simple closed curve formed by medial edges (with small turns). Let \(E_\lambda\) be the set of edges \(e\) with \(m_e\in\lambda\).
\begin{enumerate}
\item[(a)] There is a configuration \(\sigma_\lambda\) of \(E_\lambda\) such that \(\{\lambda\in\cL(\omega)\text{ and }\lambda\text{ has type p}\}=\{\omega|_{E_\lambda}=\sigma_\lambda\}\).
\item[(b)] The edges of \(E_\lambda\) that are open in \(\sigma_\lambda\) and lie inside \(\lambda\) form a closed walk \(W_\lambda\) through all primal vertices adjacent to \(\lambda\) from the inside. Let \(E_{\rm in}(\lambda)\) be the set of edges with both endpoints enclosed by \(\lambda\) that are not in \(E_\lambda\). An enclosed vertex not on \(W_\lambda\) has all its edges in \(E_{\rm in}(\lambda)\).
\item[(c)] Under \(\phi_H\), conditionally on \(\{\lambda\in\cL,\ \text{type p}\}\) and on all edges outside \(E_{\rm in}(\lambda)\), the law of \(E_{\rm in}(\lambda)\) is the random-cluster measure on the enclosed vertices and the edges \(E_{\rm in}(\lambda)\) in which the vertices of \(W_\lambda\) are wired together and the other vertices are free. We denote it \(\phi^1_{\Omega_\lambda}\). The same holds for type~d with primal and dual exchanged.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At each \(m_e\in\lambda\) the curve either crosses \(e\) or runs along it; once the primal side of \(\lambda\) is fixed to be the inner one, this determines whether \(e\) is closed or open, and conversely these states make \(\lambda\) a loop of type~p. (b) The walk is the inner boundary of the loop described in Lemma~\ref{lem:L1}(a). If an enclosed vertex \(u\) has an edge \(f\) with \(m_f\in\lambda\), then \(u\) is adjacent to \(\lambda\) from the inside and lies on \(W_\lambda\). Otherwise every edge \(f\) at \(u\) avoids \(\lambda\), which meets primal edges only near the medial vertices of the edges of \(E_\lambda\), so its other endpoint is enclosed and \(f\in E_{\rm in}(\lambda)\). (c) By the DLR property the conditional law of \(E_{\rm in}(\lambda)\) is the random-cluster measure with the boundary condition induced by the outside. By (b) only vertices of \(W_\lambda\) have edges outside \(E_{\rm in}(\lambda)\), and on \(\{\omega|_{E_\lambda}=\sigma_\lambda\}\) they are joined by the open walk \(W_\lambda\).
\end{proof}

\subsection{No doubling on the square lattice}

For a loop \(\lambda\) let \(p(\lambda)\) be its lexicographically smallest medial vertex. The following estimate is new; it is what allows us to pass from convergence of loop ensembles to a bijection between macroscopic loops on \(\Sq\).

\begin{proposition}[No doubling]\label{prop:ND}
Let \(1\le q\le4\). For \(z\in\R^2\), \(r>0\) and \(\eta>0\) let \(E(z,r,\eta)\) be the event that some loop \(\lambda\in\cL\) meets both \(B_r(z)\) and \(\C\setminus B_{2r}(z)\) and has a child \(\lambda_1\) with \(\diam\lambda_1\ge r\) and \(\dist(p(\lambda),\lambda_1)\le\eta\). There are \(C,a,r_1>0\) such that for \(z\in\R^2\), \(r\ge r_1\) and \(1\le\eta\le r/64\),
\[
 \phi_{\Sq}[E(z,r,\eta)]\le C(\eta/r)^a .
\]
\end{proposition}

\begin{proof}
All boxes are boxes of \(\Sq\) at mesh one, and \(c_0:=c_0(4)\), \(s_0:=s_0(4)\) and \(c_1\) are the constants of Corollary~\ref{cor:rsw} for \(\Sq\). Let \(E^{\rm p}(z)\) and \(E^{\rm d}(z)\) be the event \(E(z,r,\eta)\) with \(\lambda\) restricted to type~p and to type~d.

\emph{Step 1: one loop of type p.} Fix a simple closed medial curve \(\lambda\), write \(p:=p(\lambda)\), and condition on \(\{\lambda\in\cL,\ \text{type p}\}\). By Lemma~\ref{lem:L2}(c) the law of \(E_{\rm in}(\lambda)\) is \(\phi^1_{\Omega_\lambda}\), whatever the configuration outside. Suppose \(\lambda\) has a child \(\lambda_1\) with \(\diam\lambda_1\ge r\) and \(\dist(p,\lambda_1)\le\eta\). By Lemma~\ref{lem:L1}(a), \(\lambda_1\) has type~d; let \(W^*_{\lambda_1}\) be the set of open dual edges \(e^*\) with \(m_e\in\lambda_1\) on the inner side of \(\lambda_1\), a closed dual walk through all dual vertices adjacent to \(\lambda_1\) from the inside (Lemma~\ref{lem:L2}(b) for type~d). For \(e^*\in W^*_{\lambda_1}\) the edge \(e\) is closed, so \(m_e\notin\lambda\) by the last claim of Lemma~\ref{lem:L1}(a); hence \(e\notin E_\lambda\), the segment \(e\) does not meet \(\lambda\), and since \(m_e\in\lambda_1\subset\Int\lambda\), both endpoints of \(e\) are enclosed: \(e\in E_{\rm in}(\lambda)\). Every point of \(\lambda_1\) lies, up to the small turns, on the closed medial face of a dual vertex adjacent to \(\lambda_1\) from the inside, so it is within distance \(3\) of a dual vertex of \(W^*_{\lambda_1}\) (proof of Lemma~\ref{lem:L1}(b)). So \(W^*_{\lambda_1}\) has a dual vertex within \(\eta+3\) of \(p\), and, as \(\diam\lambda_1\ge r\), a dual vertex at distance at least \(r/2-3\) from \(p\), which lies outside \(\Lambda_{r/4}(p)\) when \(r\ge r_1\ge30\). Put \(s_1:=\max(\eta+3,s_0)\). We have shown that the event
\[
 \mathcal A_\lambda:=\{\text{a dual-open path of duals of edges of }E_{\rm in}(\lambda)\text{ joins }\Lambda_{s_1}(p)\text{ to the outside of }\Lambda_{r/4}(p)\}
\]
occurs.

\emph{Step 2: blocking.} Let \(K_*:=\lfloor\log_4(r/(4s_1))\rfloor\). For \(0\le k<K_*\) put \(s:=4^ks_1\), \(A_k:=E(\Lambda_{4s}(p))\setminus E(\Lambda_s(p))\), and let \(F_k\) be the event that no dual-open path of duals of edges of \(A_k\cap E_{\rm in}(\lambda)\) joins \(\Lambda_{s+2}(p)\) to the outside of \(\Lambda_{4s-2}(p)\). The sets \(A_k\cap E_{\rm in}(\lambda)\) are disjoint for distinct \(k\), and \(F_k\) is an increasing event of the edges of \(A_k\cap E_{\rm in}(\lambda)\). On \(\mathcal A_\lambda\) the dual path crosses the region between the squares of half-sides \(s+2\) and \(4s-2\) around \(p\), and every dual edge of the crossing part is the dual of an edge with both endpoints in \(\Lambda_{4s}(p)\), not both in \(\Lambda_s(p)\), since edges are shorter than \(2\); so \(\mathcal A_\lambda\subset\bigcap_kF_k^c\).

Fix \(k\) and condition on all edges other than those of \(A_k\cap E_{\rm in}(\lambda)\). By Lemma~\ref{lem:L2}(c) and SMP these edges carry a random-cluster measure whose boundary condition \(\zeta\) puts all vertices of \(W_\lambda\) in one block. Let \(\nu\) be the free random-cluster measure on the graph with edge set \(A_k\), conditioned on all edges of \(A_k\setminus E_{\rm in}(\lambda)\) being open. Its marginal on \(A_k\cap E_{\rm in}(\lambda)\) is a random-cluster measure whose boundary blocks consist of vertices joined through \(A_k\setminus E_{\rm in}(\lambda)\). An enclosed vertex not on \(W_\lambda\) has all its edges in \(E_{\rm in}(\lambda)\) (Lemma~\ref{lem:L2}(b)), so every non-trivial block of \(\nu\) consists of vertices of \(W_\lambda\) and lies in a block of \(\zeta\). By CBC the conditional law dominates the marginal of \(\nu\), and since \(F_k\) is increasing,
\[
 \PP[F_k\mid\text{other edges}]\ge\nu[F_k]\ge\nu[\text{open circuit of }A_k\text{ around }\Lambda_s(p)\text{ in Band}]\ge\phi^0_{A_k}[\text{same}]\ge c_0 .
\]
The second inequality holds because \(\nu\)-almost surely the edges of \(A_k\setminus E_{\rm in}(\lambda)\) are open, and an open circuit in the band of Corollary~\ref{cor:rsw}(a), which lies between the squares of half-sides \(s+2\) and \(4s-2\), blocks every dual-open path across it: a dual edge meets primal edges only at its own medial vertex, so a dual path crossing the circuit would use the dual of an open edge. The third holds by FKG, as \(\nu\) is \(\phi^0_{A_k}\) conditioned on an increasing event. The last is Corollary~\ref{cor:rsw}(a) with \(\lambda=4\), applied to \(\Lambda_{4s}(p)\) with free boundary condition and all edges of \(E(\Lambda_s(p))\) closed, which induces \(\phi^0_{A_k}\). Successive conditioning over the disjoint edge sets gives
\[
 \phi^1_{\Omega_\lambda}[\mathcal A_\lambda]\le(1-c_0)^{K_*}\le(1-c_0)^{-1}(4s_1/r)^{c_1}\le C(\eta/r)^{c_1},
\]
using \(s_1\le(4+s_0)\eta\) for \(\eta\ge1\).

\emph{Step 3: sum over loops.} The event that \(\lambda\) has a child as in Step~1 is contained in \(\mathcal A_\lambda\), which depends only on \(E_{\rm in}(\lambda)\). Summing over the countably many curves \(\lambda\) that meet \(B_r(z)\) and \(\C\setminus B_{2r}(z)\),
\[
 \phi_{\Sq}[E^{\rm p}(z)]\le\sum_\lambda\phi_{\Sq}[\lambda\in\cL,\ \text{type p}]\;\phi^1_{\Omega_\lambda}[\mathcal A_\lambda]\le C(\eta/r)^{c_1}\,\E_{\phi_{\Sq}}[X]\le CC_T(\eta/r)^{c_1},
\]
where \(X\) is the number of loops meeting \(B_r(z)\) and \(\C\setminus B_{2r}(z)\), bounded in expectation by \eqref{eq:EX}, which rests on \cite[Lemma~A.1]{p2}.

\emph{Step 4: type d.} The loops of \(\omega\) and of its dual configuration \(\omega^*\) on \(\Sq+h\) coincide, with types exchanged; the medial vertices, hence \(p(\lambda)\), and the children are the same. By self-duality \(\omega^*\) has the law of \(\phi_{\Sq}\) translated by \(h\), so \(\phi_{\Sq}[E^{\rm d}(z)]=\phi_{\Sq}[E^{\rm p}(z-h)]\), and Step~3 applies. The claim holds with \(a:=c_1\).
\end{proof}

\section{The full-plane CLE\texorpdfstring{\(_4\)}{4}}\label{sec:cle}

\subsection{Cited facts}\label{sec:cle-facts}

We use the following statements about conformal loop ensembles.
\begin{enumerate}
\item[(C1)] For \(\kappa\in(8/3,4]\), CLE\(_\kappa\) in a simply connected domain is a simple loop configuration: its loops are simple, pairwise disjoint and not nested \cite[Theorem~1.1, p.~5, and the definition of a simple loop configuration, p.~15]{sw}. The nested CLE\(_\kappa\) in a domain and the nested CLE\(_\kappa\) in the Riemann sphere consist of loops that are nested, pairwise disjoint and simple \cite[pp.~3--4]{kw}. The full-plane nested CLE\(_\kappa\) is the local limit of the nested CLE\(_\kappa\) in the discs \(n\mathbb U\), with which it coincides on any fixed disc with probability tending to one \cite[Section~3.2, p.~13]{kw}.
\item[(C2)] For \(\kappa\in(8/3,8)\) there is a unique law of nested loops in \(\C\), the full-plane CLE\(_\kappa\), to which CLE\(_\kappa\) in large domains converges, and it is invariant under scalings, translations and rotations \cite[Theorem~A.1, p.~34]{mww}.
\item[(C3)] The loops of the full-plane CLE\(_\kappa\) that surround \(0\) can be indexed by \(\Z\), nested from the outside in \cite[p.~8, proof of Lemma~2.6]{mww}.
\item[(C4)] For \(\kappa\in(8/3,4]\), the following are equivalent descriptions of the same random loop ensembles \cite[Section~1.4, pp.~11--12]{sw}: \emph{``1.~The random loop ensembles traced by branching Schramm-Loewner Evolution (SLE\(_\kappa\)) curves for \(\kappa\) in \((8/3,4]\). 2.~The outer-cluster-boundary ensembles of Brownian loop-soups for \(c\le1\). 3.~The (only) random loop ensembles satisfying the CLE axioms.''} It is deduced there from \cite[Theorems~1.4 and~1.6, pp.~9 and~11]{sw}. So the CLE\(_\kappa\) of Sheffield's branching SLE\(_\kappa(\kappa-6)\) construction \cite{she}, which \cite{ssw} and \cite{mww} use, has the law of the CLE\(_\kappa\) of \cite{sw}, which \cite{kw} use. In both settings the nested ensemble in a simply connected domain is obtained by sampling, given the outermost loops, independent nested ensembles inside each of them \cite[Proposition~1, p.~2]{ssw}, \cite[Section~3.1, item~3, p.~11]{kw}, so the nested ensembles have the same law as well.
\end{enumerate}
The full-plane nested CLE\(_4\) of \cite[Corollary~1.3]{hm} is the local limit of nested CLE\(_4\) in increasing domains \cite[p.~4]{hm}; by (C1), (C2) and (C4) it is the full-plane CLE\(_4\) of \cite{mww}. We write \(\Gamma\) for it. By (C1) its loops are almost surely disjoint Jordan curves. By (C2) and (C3) the loops surrounding any fixed point can a.s.\ be indexed by \(\Z\), and so simultaneously for all points of \(\mathbb Q^2\). Neither \cite{sw} nor \cite{kw} states local finiteness for the nested full-plane ensemble (\cite[p.~15]{sw} states it for one non-nested level); we prove it in Proposition~\ref{prop:LF}.

\subsection{Coupling with the square lattice}

\begin{setup}\label{setup:coupling}
Let \(a\) be the exponent of Proposition~\ref{prop:ND}. Let \(\delta_n\to0\) and let \(\cL_n\) be the loop ensemble of \(\phi^{\delta_n}_{\Sq}\). Put \(\eps_n:=2\,\du_{\rm CN}(\text{law of }\cL_n,\text{law of }\Gamma)+\delta_n\). By (H2), \(\eps_n\to0\); moreover \(\eps_n\ge\delta_n\), and \(\eps_n\) exceeds the unoriented distance between the laws, so there is a coupling with \(\PP[\du_{\rm CN}(\cL_n,\Gamma)>\eps_n]<\eps_n\) (Section~\ref{sec:CN}). Passing to a subsequence we assume \(\sum_n\eps_n<\infty\) and \(\sum_n\eps_n^a<\infty\). Each \(\cL_n\) is a function of a configuration in \(\{0,1\}^{E(\delta_n\Sq)}\), a standard Borel space, so its conditional law given \(\Gamma\) under the \(n\)-th coupling exists; taking the \(\cL_n\) conditionally independent given \(\Gamma\) couples all of them with one \(\Gamma\). By Borel--Cantelli, almost surely \(\du_{\rm CN}(\cL_n,\Gamma)\le\eps_n\) for all large \(n\). We call \(\ell\in\cL_n\) a \emph{partner} of \(L\in\Gamma\) if \(\du(\ell,L)<\eps_n\). Every sequence \(\delta_n\to0\) has a subsequence of this kind.
\end{setup}

\subsection{Local finiteness}

\begin{proposition}[Local finiteness]\label{prop:LF}
For \(R\ge1\) and \(\eps_0\in(0,1]\) let \(\cN(R,\eps_0)\) be the number of loops of \(\Gamma\) that meet \(\overline B_{R+1}\) and have diameter at least \(\eps_0/2\). There are \(C,c>0\), depending on \(R\) and \(\eps_0\), such that \(\PP[\cN(R,\eps_0)\ge k]\le Ce^{-ck\log k}\) for all \(k\ge1\). In particular, almost surely, for every compact \(K\) and every \(\eps>0\) only finitely many loops of \(\Gamma\) meet \(K\) and have diameter at least \(\eps\), and \(\Gamma\) is countable.
\end{proposition}

\begin{proof}
Work in Setup~\ref{setup:coupling}. On the event \(\{\cN(R,\eps_0)\ge k\}\) choose \(k\) distinct loops \(L_1,\dots,L_k\) of \(\Gamma\) meeting \(\overline B_{R+1}\) with diameter at least \(\eps_0/2\). They are disjoint compact sets (C1), so \(\eta:=\min_{i\ne j}\dist(L_i,L_j)>0\). For \(n\) large, \(\du_{\rm CN}(\cL_n,\Gamma)\le\eps_n\), \(1/\eps_n>\max_i\|L_i\|_\infty\) and \(2\eps_n<\eta\); then each \(L_i\) has a partner \(\ell_i\in\cL_n\), and the partners are distinct, since a common partner would give \(\dist(L_i,L_j)\le\dH(L_i,L_j)<2\eps_n\). Each \(\ell_i\) meets \(B_{R+2}\) and has diameter at least \(\eps_0/2-2\eps_n\ge\eps_0/4\). So the number \(Y_n\) of loops of \(\cL_n\) of diameter at least \(\eps_0/8\) meeting \(B_{R+2}\) satisfies \(Y_n\ge k\) for all large \(n\); the threshold \(\eps_0/8\) leaves room, both in diameter (\(\eps_0/4\) against \(\eps_0/8\)) and in radius (\(B_{R+2}\) against the \(B_{R+1+\eps_n}\) that the partners meet), for the difference, of order \(\delta_n\), between the drawings of the loops in \cite{hm} and \cite{p2}. By Fatou's lemma,
\[
 \PP[\cN(R,\eps_0)\ge k]\le\liminf_{n\to\infty}\PP[Y_n\ge k]\le C_{\eta'}e^{-c_{\eta'}k\log k},
\]
by \cite[Corollary~A.2]{p2} on \(\Sq\) (Section~\ref{sec:own}) at mesh \(\delta_n\), with \(r=(R+2)/\delta_n\) and \(\eta'=\eps_0/(8(R+2))\), averaged over the outside configuration; the condition \(r\ge16\sqrt2/\eta'\) holds for \(n\) large. Hence \(\cN(R,\eps_0)<\infty\) almost surely, simultaneously for all rational \(R\) and \(\eps_0\). Each loop is a Jordan curve of positive diameter, so \(\Gamma\) is countable.
\end{proof}

\subsection{Null events, nesting and the loop tree}

\begin{lemma}[Null events]\label{lem:N1}
Fix \(w\in\R^2\) and \(r>0\). Almost surely no loop \(L\in\Gamma\) satisfies \(\dist(w,L)=r\) or \(\sup_{z\in L}|z-w|=r\). On this event, for every loop \(L\) exactly one of the following holds: (\(\alpha\)) \(\dist(w,L)<r\); (\(\beta\)) \(\overline B_r(w)\subset\Int L\); (\(\gamma\)) \(\overline B_r(w)\subset\Ext L\). Moreover, for each \(L\) there is \(\eta>0\) such that the same alternative holds for \((\ell,w',r')\) in place of \((L,w,r)\), for every Jordan curve \(\ell\) with \(\du(\ell,L)<\eta\) and all \(|w'-w|<\eta\), \(|r'-r|<\eta\); and \(\sup_{z\in\ell}|z-w|<r\) if and only if \(\sup_{z\in L}|z-w|<r\).
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:LF}, \(\Gamma\) is countable, so the set \(\mathcal A\) of values \(\dist(w,L)\) and \(\sup_{z\in L}|z-w|\), \(L\in\Gamma\), is a countable subset of \([0,\infty)\). By (C2), \(\Gamma\) is invariant in law under \(z\mapsto w+s(z-w)\) for every \(s>0\), so \(\mathcal A\) is invariant in law under multiplication by \(s\), and \(r\mapsto\PP[r\in\mathcal A]\) is constant on \((0,\infty)\). By Fubini, \(\int_0^\infty\PP[r\in\mathcal A]\,dr/r=\E\int_0^\infty\one_{\mathcal A}(r)\,dr/r=0\), so the constant is zero. If \(\dist(w,L)>r\), the connected set \(\overline B_r(w)\) avoids \(L\) and lies in \(\Int L\) or in \(\Ext L\). Stability: \(\dist(w',\ell)\) and \(\sup_{z\in\ell}|z-w'|\) differ from the corresponding quantities for \((L,w)\) by at most \(\du(\ell,L)+|w-w'|\), and in case (\(\beta\)) or (\(\gamma\)) the winding number of \(\ell\) about \(w'\) equals \(\pm\) that of \(L\) about \(w\) (Section~\ref{sec:CN}). Take \(\eta\) smaller than a third of the distances from \(r\) to \(\dist(w,L)\) and to \(\sup_{z\in L}|z-w|\).
\end{proof}

We say that a rational \(R>0\) is \emph{admissible} if no loop of \(\Gamma\) satisfies \(\sup_{z\in L}|z|\in\{R,R-2\}\); by Lemma~\ref{lem:N1}, almost surely every rational \(R\) is admissible.

\begin{lemma}[Loop tree]\label{lem:tree}
Almost surely the following hold.
\begin{enumerate}
\item[(a)] For distinct loops \(L,L'\in\Gamma\), either \(L'\subset\Int L\), or \(L\subset\Int L'\), or \(\Int L\cap\Int L'=\varnothing\). If \(L'\subset\Int L\), then \(\Int L'\subset\Int L\) and \(\diam L'\le\diam L\).
\item[(b)] For every loop \(L\), the loops \(A\) with \(L\subset\Int A\) form an infinite chain under nesting with a smallest element, the parent of \(L\), and between \(L\) and any such \(A\) there are finitely many loops. Any two loops have a common ancestor, and children of one loop have disjoint interiors. Hence the parent--child graph is a tree and has exactly two proper two-colourings.
\item[(c)] For every closed disc \(\overline B\), the loops \(L\) with \(\overline B\subset\Int L\) are nested, and if there are any, there is an innermost one.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) holds for disjoint Jordan curves, and \(\Int L'\subset\conv L'\). (b) Pick \(z\in\Int L\cap\mathbb Q^2\) and index the loops surrounding \(z\) by \(\Z\) from the outside in, \((\gamma_j)\) (C3). Every \(A\) with \(L\subset\Int A\) surrounds \(z\), so the ancestors of \(L\) belong to this chain, and \(L=\gamma_i\) for some \(i\). The loops \(\gamma_j\), \(j\le i\), have diameter at least \(\diam L\), so by Proposition~\ref{prop:LF} only finitely many of them meet a given compact set; as \(j\to-\infty\) they therefore eventually surround any given disc around \(z\). This gives infinitely many ancestors, the parent \(\gamma_{i-1}\), the finiteness of the chain between \(L\) and any ancestor, and a common ancestor for any two loops (take a disc containing both). Two children of \(L\) cannot be nested, since one would lie strictly between the other and \(L\); by (a) their interiors are disjoint. A connected graph in which every vertex has exactly one parent and the ancestor relation is acyclic is a tree, and a tree has exactly two proper two-colourings. (c) The loops surrounding \(\overline B\) surround its centre, so they form a down-set of the chain indexed by \(\Z\); they have diameter at least that of \(\overline B\) and lie in \(\overline{\Int\gamma_j}\) for any of them \(\gamma_j\), so by Proposition~\ref{prop:LF} the down-set has a largest index unless it is empty.
\end{proof}

\begin{lemma}[Nesting under closeness]\label{lem:nest}
Let \(L,L'\) be disjoint Jordan curves and \(\ell,\ell'\) disjoint Jordan curves with \(\du(\ell,L)<\eta\) and \(\du(\ell',L')<\eta\), where \(3\eta<\dist(L,L')\). Then \(\ell'\subset\Int\ell\) if and only if \(L'\subset\Int L\).
\end{lemma}

\begin{proof}
Take \(z\in L'\) and \(z'\in\ell'\) with \(|z-z'|<\eta\). The segment \([z,z']\) stays at distance more than \(2\eta\) from \(L\), so \(z\) and \(z'\) have the same winding number with respect to \(L\), and \(\ind(\ell,z')=\pm\ind(L,z')\) because \(\dist(z',L)>\eta\) (Section~\ref{sec:CN}). Since \(\ell'\) and \(L'\) are connected and disjoint from \(\ell\) and \(L\) respectively, \(\ell'\subset\Int\ell\iff z'\in\Int\ell\iff z\in\Int L\iff L'\subset\Int L\).
\end{proof}

\section{Convergence of the two-ball probability}\label{sec:limits}

\subsection{A macroscopic bijection on the square lattice}

\begin{proposition}[Macroscopic bijection on \(\Sq\)]\label{prop:MS}
In Setup~\ref{setup:coupling}, almost surely, for every rational \(R\ge4\) and every rational \(\eps_0\in(0,1]\) there is \(n_0\) such that for \(n\ge n_0\):
\begin{enumerate}
\item[(a)] every \(L\in\Gamma\) with \(L\subset B_R\) and \(\diam L\ge\eps_0\) has exactly one partner in \(\cL_n\), which we denote \(\ell_n(L)\);
\item[(b)] the map \(L\mapsto\ell_n(L)\) is injective on these loops;
\item[(c)] every \(\ell\in\cL_n\) with \(\ell\subset B_{R-1}\) and \(\diam\ell\ge2\eps_0\) equals \(\ell_n(L)\) for some \(L\in\Gamma\) with \(L\subset B_R\) and \(\diam L\ge\eps_0\).
\end{enumerate}
\end{proposition}

\begin{proof}
Fix \(R\) and \(\eps_0\); there are countably many pairs. Let \(\cL^*\) be the set of loops of \(\Gamma\) meeting \(\overline B_{R+1}\) with diameter at least \(\eps_0/2\). It is finite by Proposition~\ref{prop:LF}, its loops are disjoint (C1), so \(\eta_0:=\min\{\dist(L,L'):L\ne L'\in\cL^*\}>0\), and each \(L\in\cL^*\) has a point \(z_L\in\Int L\) with \(\dist(z_L,L)=:\iota_L>0\). Take \(n\) so large that \(\du_{\rm CN}(\cL_n,\Gamma)\le\eps_n\), \(1/\eps_n>R+1\), \(2\eps_n<\eta_0\) and \(\eps_n<\min_L\iota_L\).

\emph{Existence.} A loop \(L\subset B_R\) has \(\|L\|_\infty<R<1/\eps_n\), so it has a partner.

\emph{Injectivity.} A common partner \(\ell\) of \(L\ne L'\) in \(\cL^*\) would give \(\dist(L,L')\le\dH(L,L')<2\eps_n<\eta_0\).

\emph{Uniqueness.} Let \(\ell\ne\ell'\) be partners of \(L\in\cL^*\) with \(L\subset B_R\) and \(\diam L\ge\eps_0\), and put \(z:=z_L\). Since \(\dist(z,L)>\eps_n\), the point \(z\) has nonzero winding number with respect to \(\ell\) and \(\ell'\) (Section~\ref{sec:CN}; the matching is unoriented, so only the zero or non-zero status of winding numbers is preserved). So the disjoint Jordan curves \(\ell,\ell'\) have intersecting interiors and are nested, say \(\ell'\subset\Int\ell\). A point \(w\) with \(\dist(w,L)>\eps_n\) lies in \(\Int\ell\) if and only if it lies in \(\Int L\), if and only if it lies in \(\Int\ell'\). Hence the closed region between \(\ell\) and \(\ell'\) lies in the closed \(\eps_n\)-neighbourhood of \(L\). Let \(\ell_1\) be the child of \(\ell\) with \(\ell'\subset\overline{\Int\ell_1}\) (the first step of the path from \(\ell\) to \(\ell'\) in the discrete loop tree). For \(w\in L\) pick \(u\in\ell\) and \(u'\in\ell'\) with \(|u-w|,|u'-w|<\eps_n\). The segment \([u,u']\subset B_{\eps_n}(w)\) joins \(u\in\Ext\ell_1\) to \(u'\in\overline{\Int\ell_1}\), so it meets \(\ell_1\), and \(\dist(w,\ell_1)<\eps_n\). The point \(p(\ell)\) lies on \(\ell\) up to the small turns at the medial vertices, which cost less than \(\eps_n\). So it is within \(2\eps_n\) of \(L\), and \(\dist(p(\ell),\ell_1)<3\eps_n\). Moreover \(\diam\ell_1\ge\diam\ell'\ge\eps_0-2\eps_n\ge\eps_0/2\), and \(\ell\) meets \(B_{R+1}\) and has diameter at least \(\eps_0/2\). Cover \(B_{R+1}\) by the discs \(B_{\eps_0/32}(z_j)\), \(z_j\in(\eps_0/64)\Z^2\cap B_{R+2}\), at most \(C(R/\eps_0)^2\) of them. Some \(B_{\eps_0/32}(z_j)\) contains a point of \(\ell\), and \(\ell\) leaves \(B_{\eps_0/16}(z_j)\). So the event of Proposition~\ref{prop:ND} occurs at mesh \(\delta_n\) for some \(z_j\), with \(r=\eps_0/32\) and \(\eta=3\eps_n\); in lattice units \(r/\delta_n\ge r_1\) and \(1\le\eta/\delta_n\le r/(64\delta_n)\) for \(n\) large, because \(\eps_n\ge\delta_n\) and \(\eps_n\to0\). By Proposition~\ref{prop:ND} this has probability at most \(C(R/\eps_0)^2(96\eps_n/\eps_0)^a\), which is summable in \(n\). By Borel--Cantelli it happens for finitely many \(n\) only, so for \(n\) large every such \(L\) has exactly one partner.

\emph{The discrete side.} Let \(\ell\in\cL_n\) with \(\ell\subset B_{R-1}\) and \(\diam\ell\ge2\eps_0\). Since \(\dCN\) is two-sided and \(\|\ell\|_\infty<1/\eps_n\), there is \(L\in\Gamma\) with \(\du(\ell,L)<\eps_n\); then \(L\subset B_R\) and \(\diam L\ge2\eps_0-2\eps_n\ge\eps_0\), and \(\ell\) is a partner of \(L\), so \(\ell=\ell_n(L)\) by uniqueness.
\end{proof}

\subsection{Stability of the two-ball test}

Fix \(x\ne y\) and \(\rho\in(0,|x-y|/2)\) and put \(D_0:=\min(|x-y|-2\rho,\,2\rho)\). A discrete or continuum loop \(\ell\) is good for \((a,b,r)\) if \(K(\ell)\) meets \(B_r(a)\) and \(B_r(b)\). Since \(K(\ell)\) meets \(B\) only if \(B\) meets \(\Int\ell\cup\ell\subset\conv\ell\), a loop good for \((a,b,r)\) has diameter at least \(|a-b|-2r\).

\begin{lemma}[Transfer]\label{lem:transfer}
Let \(R\) be admissible, \(\eps_0\in(0,\min(1,D_0/4)]\) rational, and \(\cM:=\{L\in\Gamma:L\subset B_R,\ \diam L\ge\eps_0\}\), a finite set by Proposition~\ref{prop:LF}. Assume that the conclusions of Lemma~\ref{lem:N1} hold for \((w,r)\in\{(x,\rho),(y,\rho)\}\). Let \(\lambda_n\) be the loop ensemble of a configuration on \(\delta_nH\), \(H\in\{G,\Sq\}\), \(\delta_n\to0\), with no infinite primal or dual cluster, and let \(\psi_n\colon\cM\to\lambda_n\) satisfy, for all large \(n\):
\begin{enumerate}
\item[(i)] \(\psi_n\) is injective;
\item[(ii)] \(\kappa_n:=\max_{L\in\cM}\du(\psi_n(L),L)\to0\);
\item[(iii)] every \(\ell\in\lambda_n\) with \(\ell\subset B_{R-2}\) and \(\diam\ell\ge3\eps_0\) belongs to \(\psi_n(\cM)\).
\end{enumerate}
Then for all sequences \(a_n\to x\), \(b_n\to y\), \(r_n\to\rho\) there is \(n_1\) such that for \(n\ge n_1\):
\begin{enumerate}
\item[(a)] for \(L,L'\in\cM\) with \(L\subset B_{R-2}\): if \(L'\) is a child of \(L\) and \(\diam L'\ge D_0\), then \(\psi_n(L')\) is a child of \(\psi_n(L)\); if \(\psi_n(L')\) is a child of \(\psi_n(L)\), then \(L'\) is a child of \(L\);
\item[(b)] a loop \(\ell\in\lambda_n\) with \(\ell\subset B_{R-2}\) is good for \((a_n,b_n,r_n)\) if and only if \(\ell=\psi_n(L)\) for some \(L\subset B_{R-2}\) that is good for \((x,y,\rho)\).
\end{enumerate}
\end{lemma}

\begin{proof}
Since \(\cM\) is finite, it suffices to prove each claim for fixed loops of \(\cM\) and \(n\) large.

\emph{Step 0.} By admissibility of \(R\), Lemma~\ref{lem:N1} with \(w=0\) and (ii), for \(n\) large \(\psi_n(L)\subset B_{R-2}\) if and only if \(L\subset B_{R-2}\), for every \(L\in\cM\). Distinct loops of \(\cM\) are at positive distance, so by Lemma~\ref{lem:nest} and (ii), for \(n\) large \(\psi_n(L')\subset\Int\psi_n(L)\) if and only if \(L'\subset\Int L\), for all distinct \(L,L'\in\cM\).

\emph{(a).} Let \(L'\) be a child of \(L\) with \(\diam L'\ge D_0\). By Step~0, \(\psi_n(L')\subset\Int\psi_n(L)\). Suppose a loop \(m\in\lambda_n\) satisfies \(\psi_n(L')\subset\Int m\) and \(m\subset\Int\psi_n(L)\). Then \(m\subset\conv\psi_n(L)\subset B_{R-2}\) and \(\diam m\ge\diam\psi_n(L')\ge D_0-2\kappa_n>3\eps_0\), so \(m=\psi_n(M)\) with \(M\in\cM\) by (iii), and \(M\ne L,L'\) by (i). By Step~0, \(L'\subset\Int M\) and \(M\subset\Int L\), contradicting that \(L'\) is a child of \(L\). Conversely, if \(\psi_n(L')\) is a child of \(\psi_n(L)\), then \(L'\subset\Int L\) by Step~0, and a loop \(M\in\Gamma\) with \(L'\subset\Int M\), \(M\subset\Int L\) would satisfy \(\diam M\ge\eps_0\) and \(M\subset B_R\), so \(M\in\cM\) and \(\psi_n(M)\) would lie strictly between \(\psi_n(L')\) and \(\psi_n(L)\) by Step~0.

\emph{(b).} Fix \(L\in\cM\) with \(L\subset B_{R-2}\) and consider the disc \(B_\rho(x)\); the disc about \(y\) is the same. By Lemma~\ref{lem:N1}, \(B_\rho(x)\not\subset\Ext L\) if and only if alternative (\(\alpha\)) or (\(\beta\)) holds for \((L,x,\rho)\), and by stability, for \(n\) large the same alternative holds for \((\psi_n(L),a_n,r_n)\); so \(B_{r_n}(a_n)\not\subset\Ext\psi_n(L)\) if and only if \(B_\rho(x)\not\subset\Ext L\). A child \(L'\) of \(L\) with \(B_\rho(x)\subset\Int L'\) satisfies (\(\beta\)) for \((L',x,\rho)\) and has \(\diam L'\ge2\rho\ge D_0\); by (a), \(\psi_n(L')\) is a child of \(\psi_n(L)\), and by stability \(B_{r_n}(a_n)\subset\Int\psi_n(L')\) for \(n\) large. Conversely, suppose that for infinitely many \(n\) some child \(\ell'_n\) of \(\psi_n(L)\) satisfies \(B_{r_n}(a_n)\subset\Int\ell'_n\). Then \(\diam\ell'_n\ge2r_n>3\eps_0\) and \(\ell'_n\subset B_{R-2}\), so \(\ell'_n=\psi_n(L'_n)\) with \(L'_n\in\cM\) by (iii); along a subsequence \(L'_n=L'\) is fixed, and \(L'\) is a child of \(L\) by (a). The alternative for \((\psi_n(L'),a_n,r_n)\) is that for \((L',x,\rho)\), and it must be (\(\beta\)); so \(B_\rho(x)\subset\Int L'\). Hence, for \(n\) large, \(K(\psi_n(L))\) meets \(B_{r_n}(a_n)\) if and only if \(K(L)\) meets \(B_\rho(x)\).

Now let \(L\subset B_{R-2}\) be good for \((x,y,\rho)\). Then \(\diam L\ge|x-y|-2\rho\ge D_0\ge\eps_0\), so \(L\in\cM\), and for \(n\) large \(\psi_n(L)\subset B_{R-2}\) is good for \((a_n,b_n,r_n)\). Conversely, a loop \(\ell\subset B_{R-2}\) of \(\lambda_n\) that is good for \((a_n,b_n,r_n)\) has \(\diam\ell\ge|a_n-b_n|-2r_n>3\eps_0\) for \(n\) large, so \(\ell=\psi_n(L)\) with \(L\in\cM\) by (iii), \(L\subset B_{R-2}\) by Step~0, and \(L\) is good by the previous paragraph.
\end{proof}

\subsection{The two-ball limit on the square lattice}

\begin{proposition}\label{prop:SS}
Let \(x\ne y\), \(0<\rho<|x-y|/2\), and let \(a_\delta\to x\), \(b_\delta\to y\). Then \(Y^{\Sq}_\delta(a_\delta,b_\delta;\rho)\to Y(x,y;\rho)\). The function \(\rho\mapsto Y(x,y;\rho)\) is non-decreasing, continuous and positive on \((0,|x-y|/2)\), and \(Y\) is invariant under translations and rotations of the pair \((x,y)\).
\end{proposition}

This is the scheme of \cite[Section~2 and proof of Theorem~3.1]{p1} at \(\kappa=4\), with the matching with multiplicity used there replaced by Proposition~\ref{prop:MS}, and the topology of the CLE replaced by that of disjoint Jordan curves.

\begin{proof}
\emph{Step A: properties of \(Y\).} \(K(L)\) meets \(B\) is monotone in \(B\), so \(N_\rho\) is non-decreasing in \(\rho\). Invariance follows from (C2), since \(N_\rho(x,y)\) is defined from \(\Gamma\) in a way that commutes with isometries. For continuity at \(\rho\), fix \(\eta>0\) with \(\rho-\eta>0\) and \(\rho+\eta<|x-y|/2\), and \(M'\) with \(\overline B_{\rho+\eta}(x)\cup\overline B_{\rho+\eta}(y)\subset B_{M'}\). A loop good for some \(\rho'\in[\rho-\eta,\rho+\eta]\) has diameter at least \(|x-y|-2\rho-2\eta>0\). Either it meets \(\overline B_{M'}\), and there are finitely many such loops (Proposition~\ref{prop:LF}), or it avoids \(\overline B_{M'}\). In the latter case the disc \(B_{\rho'}(x)\), which is not in \(\Ext L\) and does not meet \(L\), lies in \(\Int L\), so \(\overline B_{M'}\subset\Int L\), and no child of \(L\) surrounds \(\overline B_{M'}\); so \(L\) is the innermost loop surrounding \(\overline B_{M'}\) (Lemma~\ref{lem:tree}(c)). Thus finitely many loops can be good for \(\rho'\) near \(\rho\). For each of them, Lemma~\ref{lem:N1} at \((x,\rho)\) and \((y,\rho)\), applied to the loop itself and to the at most one child containing \(x\) (respectively \(y\)) in its interior (children have disjoint interiors), shows that it is good for \(\rho'\) close to \(\rho\) if and only if it is good for \(\rho\). So \(N_{\rho'}\to N_\rho\) almost surely as \(\rho'\to\rho\), and \(\E N_{\rho'}\to\E N_\rho\) by bounded convergence (\(N\le2\)).

\emph{Step B: convergence of the type count.} For \(\rho'\in(0,|x-y|/2)\) let \(N^\delta(\rho')\) be the number of \(\tau\in\{\mathrm p,\mathrm d\}\) such that some cluster of kind \(\tau\) (primal or dual) of \(\phi^\delta_{\Sq}\) has vertices in both \(B_{\rho'}(a_\delta)\) and \(B_{\rho'}(b_\delta)\). We claim \(\E N^\delta(\rho')\to\E N_{\rho'}(x,y)\). Let \(\delta\to0\) along a sequence; passing to a subsequence, we are in Setup~\ref{setup:coupling}, and write \(\delta_n\), \(a_n\), \(b_n\). Fix an admissible \(R\ge4\) and a rational \(\eps_0\le\min(1,D_0(\rho')/4)\), where \(D_0(\rho')\) is \(D_0\) with \(\rho'\) in place of \(\rho\). For a radius \(r\) let \(N_n^{(R)}(r)\) be the number of types of the loops \(\ell\subset B_{R-2}\) of \(\cL_n\) that are good for \((a_n,b_n,r)\), and \(N^{(R)}_{\rho'}\) the number of colour classes containing a loop \(L\subset B_{R-2}\) good for \((x,y,\rho')\). Let \(M:=|x|+|y|+\rho'+1\) and let \(\mathrm{Cross}_n\) be the event of a primal or a dual path at mesh \(\delta_n\) from \(B_M\) to \(\C\setminus B_{R-3}\). By Lemma~\ref{lem:L1}(b),(c),
\[
 N_n^{(R)}(\rho'-3\delta_n)\le N^{\delta_n}(\rho')\le N_n^{(R)}(\rho')+2\,\one\{\mathrm{Cross}_n\}.
\]
Indeed, if a cluster of kind \(\tau\) has vertices in both discs, its outer loop is good for \(\rho'\); if that loop is not contained in \(B_{R-2}\), the cluster has a vertex within \(3\delta_n\) of \(\C\setminus B_{R-2}\) and a vertex in \(B_M\). Conversely the cluster of a loop good for \(\rho'-3\delta_n\) has vertices in both discs of radius \(\rho'\). By Corollary~\ref{cor:rsw}(c) on \(\Sq\), \(\PP[\mathrm{Cross}_n]\le C(M/R)^{c_1}\) uniformly in \(n\).

Apply Lemma~\ref{lem:transfer} with \(\lambda_n=\cL_n\), \(\psi_n=\ell_n\) (Proposition~\ref{prop:MS} gives (i)--(iii)) and \(r_n\in\{\rho'-3\delta_n,\rho'\}\): for \(n\) large the good loops of \(\cL_n\) in \(B_{R-2}\) are the partners \(\ell_n(L)\) of the good loops \(L\subset B_{R-2}\) of \(\Gamma\). It remains to compare types with colours. For two good loops \(L_1,L_2\subset B_{R-2}\) let \(A\) be a common ancestor and \(\mathcal P\) the path from \(L_1\) to \(L_2\) through \(A\) in the loop tree (Lemma~\ref{lem:tree}); it is finite, and its loops have diameter at least \(\min(\diam L_1,\diam L_2)\ge D_0(\rho')\) and lie in \(\Int A\cup A\). Choose an admissible \(R'\ge R\) with \(A\subset B_{R'-2}\) for all the finitely many pairs. Lemma~\ref{lem:transfer}(a) in the window \(R'\) shows that the partners of consecutive loops of \(\mathcal P\) are parent and child; the partner map does not depend on the window, since partners are unique. So the partners of \(\mathcal P\) form a path of the same length in the discrete loop forest. Types alternate between parent and child (Lemma~\ref{lem:L1}(a)) and so do colours, hence \(\ell_n(L_1)\) and \(\ell_n(L_2)\) have the same type if and only if \(L_1\) and \(L_2\) have the same colour. Therefore \(N_n^{(R)}(r_n)=N^{(R)}_{\rho'}\) for \(n\) large, almost surely. By bounded convergence,
\[
 \E N^{(R)}_{\rho'}\le\liminf_n\E N^{\delta_n}(\rho')\le\limsup_n\E N^{\delta_n}(\rho')\le\E N^{(R)}_{\rho'}+2C(M/R)^{c_1}.
\]
As \(R\to\infty\) along admissible rationals, \(N^{(R)}_{\rho'}\uparrow N_{\rho'}\), since good loops are bounded. This proves the claim along the subsequence, and the limit does not depend on it.

\emph{Step C: types by self-duality.} Write \(Y^{\rm p}_\delta(a,b;r):=Y^{\Sq}_\delta(a,b;r)\). By self-duality, the probability that a dual cluster has dual vertices in \(B_r(a)\) and \(B_r(b)\) is \(Y^{\rm p}_\delta(a-\delta h,b-\delta h;r)\), and \(B_{r-\delta}(a)\subset B_r(a-\delta h)\subset B_{r+\delta}(a)\). Hence
\[
 2Y^{\rm p}_\delta(a_\delta,b_\delta;r-\delta)\le\E N^\delta(r)\le2Y^{\rm p}_\delta(a_\delta,b_\delta;r+\delta).
\]
For \(\rho^-<\rho<\rho^+\) and \(\delta\) small this gives \(\frac12\E N^\delta(\rho^-)\le Y^{\rm p}_\delta(a_\delta,b_\delta;\rho)\le\frac12\E N^\delta(\rho^+)\). By Step~B the liminf and limsup of \(Y^{\rm p}_\delta(a_\delta,b_\delta;\rho)\) lie between \(\frac12\E N_{\rho^-}\) and \(\frac12\E N_{\rho^+}\), and by Step~A both tend to \(Y(x,y;\rho)\) as \(\rho^\pm\to\rho\).

\emph{Step D: positivity.} By Corollary~\ref{cor:rsw}(a),(b) and FKG, an open circuit around \(a_\delta\) inside \(B_\rho(a_\delta)\), one around \(b_\delta\) inside \(B_\rho(b_\delta)\), and a bounded number, depending on \(|x-y|/\rho\), of crossings of rectangles joining them occur together with probability at least \(c(x,y,\rho)>0\), uniformly in small \(\delta\). So \(Y(x,y;\rho)>0\).
\end{proof}

\subsection{Comparison of \texorpdfstring{\(G\)}{G} with the square lattice}

\begin{proposition}\label{prop:C}
Let \(x\ne y\), \(0<\rho<|x-y|/2\), and let \(a_\delta\to x\), \(b_\delta\to y\). Then
\[
 Y^G_\delta(a_\delta,b_\delta;\rho)-Y^{\Sq}_\delta(a_\delta,b_\delta;\rho)\to0 .
\]
\end{proposition}

\begin{corollary}\label{cor:SG}
Under the same assumptions, \(Y^G_\delta(a_\delta,b_\delta;\rho)\to Y(x,y;\rho)\).
\end{corollary}

\begin{proof}[Proof of Proposition~\ref{prop:C}]
\emph{Coupling.} The statement (H1) is formulated with \(\phi^\delta_{\sqrt2\Z^2}\). Hansen and Manolescu prove their Theorem~1.1 from their Theorem~4.1, a coupling with \(\phi_{\Z^2}\) \cite[p.~21]{hm}, where \(\Z^2\) denotes \(\sqrt2\,\Z^2\) rotated by \(\pi/4\) \cite[p.~5]{hm}, that is, \(\Sq\); so (H1) gives \(\dCN(\phi^\delta_G,\phi^\delta_{\Sq})\le\delta^c\). Let \(\delta_n\to0\) and \(\beta_n:=2\delta_n^c\), with \(c\) from (H1). Since \(\dCN(\phi^{\delta_n}_G,\phi^{\delta_n}_{\Sq})\le\delta_n^c<\beta_n\) and \(\dCN\) between laws is an infimum, there is a coupling of \(\omega^n_G\sim\phi^{\delta_n}_G\) and \(\omega^n_{\Sq}\sim\phi^{\delta_n}_{\Sq}\) with \(\PP[\dCN(\omega^n_G,\omega^n_{\Sq})>\beta_n]<\beta_n\), for loops oriented with the dual open edges on their left (Section~\ref{sec:CN}). Pass to a subsequence with \(\sum_n\beta_n<\infty\) on which Setup~\ref{setup:coupling} holds for \(\omega^n_{\Sq}\), and attach \(\omega^n_G\) through its conditional law given \(\omega^n_{\Sq}\). Almost surely, for \(n\) large, \(\dCN(\omega^n_G,\omega^n_{\Sq})\le\beta_n\) and Proposition~\ref{prop:MS} holds. A loop of \(\omega^n_G\) is a \(G\)-partner of a loop \(\ell\) of \(\omega^n_{\Sq}\) if their oriented distance \(d\) is less than \(\beta_n\).

\emph{Claim.} Almost surely, for every admissible \(R\ge4\) and rational \(\eps_0\in(0,1]\), for \(n\) large: every \(\ell_n(L)\) with \(L\in\cM:=\{L\in\Gamma:L\subset B_R,\ \diam L\ge\eps_0\}\) has exactly one \(G\)-partner, denoted \(\ell^G_n(L)\); the map \(L\mapsto\ell^G_n(L)\) is injective; every loop \(\ell\) of \(\omega^n_G\) with \(\ell\subset B_{R-2}\) and \(\diam\ell\ge3\eps_0\) is \(\ell^G_n(L)\) for some \(L\in\cM\); \(\ell^G_n(L)\) has the orientation of \(\ell_n(L)\); and \(\du(\ell^G_n(L),L)<\beta_n+\eps_n\).

\emph{Proof of the claim.} Let \(\eta_1>0\) be the minimal distance between distinct loops of \(\Gamma\) that meet \(\overline B_{R+3}\) and have diameter at least \(\eps_0/8\) (finitely many, Proposition~\ref{prop:LF}), and take \(n\) so large that \(4\beta_n+4\eps_n<\eta_1\) and \(1/\beta_n,1/\eps_n>R+3\).

\emph{Existence:} \(\ell_n(L)\subset B_{R+1}\), so it has a \(G\)-partner.

\emph{Uniqueness:} suppose \(\ell^1\ne\ell^2\) are \(G\)-partners of \(\ell_{\Sq}:=\ell_n(L)\). Pick \(z\in\Int L\) with \(\dist(z,L)>2\beta_n+2\eps_n\) (possible for \(n\) large, \(L\) ranging over a finite set). Then \(\dist(z,\ell_{\Sq})>\beta_n\), so \(z\) has the same nonzero winding number with respect to \(\ell^1\), \(\ell^2\) and \(\ell_{\Sq}\) (oriented closeness, Section~\ref{sec:CN}); the three curves have the same orientation, and \(\ell^1,\ell^2\) are nested, say \(\ell^2\subset\Int\ell^1\). As in the proof of Proposition~\ref{prop:MS}, the closed region \(\mathcal A\) between \(\ell^1\) and \(\ell^2\) lies in the closed \(\beta_n\)-neighbourhood of \(\ell_{\Sq}\). Equal orientations mean equal types, and types alternate between parent and child (Lemma~\ref{lem:L1}(a)), so the path from \(\ell^1\) down to \(\ell^2\) in the loop tree of \(\omega^n_G\) has even length at least \(2\). Its first step is a child \(\ell''\) of \(\ell^1\) with \(\ell^2\subset\Int\ell''\); it has the orientation opposite to \(\ell_{\Sq}\), lies in \(\mathcal A\subset B_{R+2}\), and has \(\diam\ell''\ge\diam\ell^2\ge\diam L-2\eps_n-2\beta_n\ge\eps_0/2\). Let \(\ell''_{\Sq}\) be an oriented partner of \(\ell''\) in \(\omega^n_{\Sq}\) (it exists by two-sidedness, \(\|\ell''\|_\infty<1/\beta_n\)). It has the orientation of \(\ell''\), so \(\ell''_{\Sq}\ne\ell_{\Sq}\); it lies in the \(2\beta_n\)-neighbourhood of \(\ell_{\Sq}\), hence in the \((2\beta_n+\eps_n)\)-neighbourhood of \(L\), and has diameter at least \(\eps_0/4\). By two-sidedness of \(\du_{\rm CN}(\cL_n,\Gamma)\le\eps_n\), \(\ell''_{\Sq}\) has a partner \(L''\in\Gamma\), which lies in the \((2\beta_n+2\eps_n)\)-neighbourhood of \(L\), meets \(\overline B_{R+3}\) and has diameter at least \(\eps_0/8\). So \(\dist(L'',L)<\eta_1\) and \(L''=L\). Then \(\ell_{\Sq}\) and \(\ell''_{\Sq}\) are two distinct partners of \(L\), contradicting Proposition~\ref{prop:MS}(a).

\emph{Injectivity:} if \(\ell^G_n(L)=\ell^G_n(L')\), every point of \(L\) is within \(2\eps_n+2\beta_n<\eta_1\) of \(L'\), so \(L=L'\).

\emph{Image:} a loop \(\ell\) of \(\omega^n_G\) with \(\ell\subset B_{R-2}\) and \(\diam\ell\ge3\eps_0\) has an oriented partner \(\ell_{\Sq}\subset B_{R-1}\) with \(\diam\ell_{\Sq}\ge3\eps_0-2\beta_n\ge2\eps_0\); by Proposition~\ref{prop:MS}(c), \(\ell_{\Sq}=\ell_n(L)\) with \(L\in\cM\), and \(\ell=\ell^G_n(L)\) by uniqueness.

\emph{Orientation and distance:} oriented partners have the same winding signs, and \(\du\le d\) satisfies the triangle inequality. This proves the claim.

\emph{Conclusion.} Fix an admissible \(R\ge4\) and a rational \(\eps_0\le\min(1,D_0/4)\). For \(H\in\{G,\Sq\}\) let \(\widetilde Y^H_n\) be the event that \emph{some} open cluster of \(\omega^n_H\) with a vertex in \(B_\rho(a_n)\) and a vertex in \(B_\rho(b_n)\) has its outer loop contained in \(B_{R-2}\), and let \(F^H_n(r)\) be the event that some loop of type~p of \(\omega^n_H\) contained in \(B_{R-2}\) is good for \((a_n,b_n,r)\). As in Step~B of the proof of Proposition~\ref{prop:SS},
\[
 0\le\one\{Y^{H}_n\}-\one\{\widetilde Y^H_n\}\le\one\{\mathrm{Cross}^H_n\},\qquad\one\{F^H_n(\rho-3\delta_n)\}\le\one\{\widetilde Y^H_n\}\le\one\{F^H_n(\rho)\},
\]
where \(Y^H_n\) is the event defining \(Y^H_{\delta_n}(a_n,b_n;\rho)\) and \(\PP[\mathrm{Cross}^H_n]\le C(M/R)^{c_1}\) with \(M=|x|+|y|+\rho+1\), by Corollary~\ref{cor:rsw}(c) on \(H\). Apply Lemma~\ref{lem:transfer} on \(\Sq\) with \(\psi_n=\ell_n\), and on \(G\) with \(\psi_n=\ell^G_n\); the claim provides (i)--(iii) for the latter. For \(n\) large and \(r_n\in\{\rho-3\delta_n,\rho\}\), the good loops in \(B_{R-2}\) are, on both graphs, the images of the good loops \(L\subset B_{R-2}\) of \(\Gamma\). Type~p means clockwise, and \(\ell^G_n(L)\) and \(\ell_n(L)\) have the same orientation. So for \(n\) large both \(F^G_n(r_n)\) and \(F^{\Sq}_n(r_n)\) coincide with
\[
 J_n:=\{\text{some }L\subset B_{R-2}\text{ good for }(x,y,\rho)\text{ has }\ell_n(L)\text{ clockwise}\},
\]
and therefore \(\one\{\widetilde Y^G_n\}=\one\{\widetilde Y^{\Sq}_n\}\) for \(n\) large, almost surely. By bounded convergence,
\[
 \limsup_n\bigl|Y^G_{\delta_n}(a_n,b_n;\rho)-Y^{\Sq}_{\delta_n}(a_n,b_n;\rho)\bigr|\le2C(M/R)^{c_1},
\]
and \(R\to\infty\) gives the claim along the subsequence. Every sequence \(\delta\to0\) has such a subsequence.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:SG}]
Combine Propositions~\ref{prop:C} and~\ref{prop:SS}.
\end{proof}

\begin{remark}
Doubling on \(G\) is excluded by the orientation of (H1) alone: two loops of \(G\) near one loop of \(\Sq\) force a loop of \(G\) of the opposite orientation between them, whose partner on \(\Sq\) would double the square-lattice side, which Proposition~\ref{prop:ND} excludes. No estimate of the type of Proposition~\ref{prop:ND} is needed on \(G\). Without orientations, (H2) on \(G\) would not determine the types of the loops of \(G\), since \(G\) is not self-dual in general.
\end{remark}

\section{The continuum ratio}\label{sec:Z}

\begin{theorem}\label{thm:ratio}
For \(x\ne0\) and \(|e|=1\),
\[
 \lim_{\rho\to0}\frac{Y(0,x;\rho)}{Y(0,e;\rho)}=|x|^{-1/4}.
\]
\end{theorem}

The proof identifies the exponent of \(Y(0,e_1;\rho)\) as \(\rho\to0\), and no constant. The ratio has a limit by the factorization of Section~\ref{sec:lattice} run on \(\Sq\), and exact scale invariance of \(\Gamma\) makes this limit a power of \(|x|\) (Section~\ref{sec:power}). The exponent of this power is the exponent of \(Y(0,e_1;\rho)\), which lattice arm events compare with the square of a continuum one-arm probability (Section~\ref{sec:sandwich}). The law of the conformal radii of the nested CLE\(_4\) gives this probability the exponent \(1/8\) (Sections~\ref{sec:cle-inputs} and~\ref{sec:onearm}).

\subsection{The limit is a power}\label{sec:power}

\begin{lemma}\label{lem:exist}
For \(r>0\) the limit \(f(r):=\lim_{\rho\to0}Y(0,re_1;\rho)/Y(0,e_1;\rho)\) exists in \((0,\infty)\).
\end{lemma}

\begin{proof}
The proof of Theorem~\ref{thm:main} in Section~\ref{sec:proof}, up to and including \eqref{eq:sandwich}, uses Propositions~\ref{prop:factor} and~\ref{prop:SS} and Corollary~\ref{cor:SG}, and not Theorem~\ref{thm:ratio}. Run it with \(G=\Sq\), \(x=0\) and \(y=re_1\), and with Proposition~\ref{prop:SS} in place of Corollary~\ref{cor:SG}. Then (H1) is not used: Proposition~\ref{prop:SS} rests on (H2), and Proposition~\ref{prop:factor} is a lattice statement, proved in Section~\ref{sec:lattice} for every bi-periodic isoradial graph. The translation group of \(\Sq\) is \(\{(m,n)\in\Z^2:m+n\text{ even}\}\), so \(t_\delta:=(2\lfloor1/(2\delta)\rfloor,0)\) satisfies \(\delta t_\delta\to e_1\); take any vertices \(v_\delta\to0\) and \(w_\delta\to re_1\) of \(\delta\Sq\). By \eqref{eq:sandwich}, the limit superior \(L^+\) and the limit inferior \(L^-\) as \(\delta\to0\) of \(\phi^\delta_{\Sq}[v_\delta\lra w_\delta]/(a_\delta(v_\delta)a_\delta(w_\delta))\) satisfy
\[
 (1-\eps(\rho))\,g(\rho)\le L^-\le L^+\le(1+\eps(\rho))\,g(\rho),\qquad g(\rho):=\frac{Y(0,re_1;\rho)}{Y(0,e_1;\rho)},
\]
for all small \(\rho>0\), where \(\eps(\rho):=C(\rho/d_0)^c\to0\). Here \(g(\rho)\in(0,\infty)\) by the positivity in Proposition~\ref{prop:SS}, and \(L^\pm\) do not depend on \(\rho\). Hence \(0<L^-\le L^+<\infty\) and \(L^+\le\frac{1+\eps(\rho)}{1-\eps(\rho)}L^-\) for every small \(\rho\), so \(L^+=L^-=:L\), and \(g(\rho)\in[L/(1+\eps(\rho)),L/(1-\eps(\rho))]\) tends to \(L\) as \(\rho\to0\).
\end{proof}

\begin{lemma}\label{lem:power}
There is \(\beta\ge0\) such that \(f(r)=r^{-\beta}\) for all \(r>0\), and \(\log Y(0,e_1;\rho)/\log\rho\to\beta\) as \(\rho\to0\).
\end{lemma}

\begin{proof}
For \(s>0\) the similarity \(z\mapsto z/s\) maps \(\Gamma\) to a loop ensemble \(\Gamma/s\) with the law of \(\Gamma\), by (C2). It preserves interiors, exteriors and children, hence the relation \eqref{eq:K-meets} and the colour classes. So \(N_\rho(0,sw)\) computed from \(\Gamma\) equals \(N_{\rho/s}(0,w)\) computed from \(\Gamma/s\), and
\begin{equation}\label{eq:scaling}
 Y(0,sw;\rho)=Y(0,w;\rho/s)\qquad(w\ne0,\ s>0,\ 0<\rho<s|w|/2).
\end{equation}
Put \(g_r(\rho):=Y(0,re_1;\rho)/Y(0,e_1;\rho)\). By \eqref{eq:scaling}, for \(r,s>0\) and small \(\rho\),
\[
 g_{rs}(\rho)=\frac{Y(0,rse_1;\rho)}{Y(0,se_1;\rho)}\cdot\frac{Y(0,se_1;\rho)}{Y(0,e_1;\rho)}=g_r(\rho/s)\,g_s(\rho),
\]
and Lemma~\ref{lem:exist} gives \(f(rs)=f(r)f(s)\) as \(\rho\to0\), with \(f(1)=1\). For \(r\ge1\), \eqref{eq:scaling} and monotonicity in the radius (Proposition~\ref{prop:SS}) give \(Y(0,re_1;\rho)=Y(0,e_1;\rho/r)\le Y(0,e_1;\rho)\), so \(f(r)\le1\). The function \(h(t):=-\log f(e^t)\) on \(\R\) is therefore additive and non-negative on \([0,\infty)\), hence non-decreasing, since \(h(t+u)-h(t)=h(u)\ge0\) for \(u\ge0\). An additive function satisfies \(h(t)=t\,h(1)\) for rational \(t\), and a monotone one then for all real \(t\); so \(f(r)=r^{-\beta}\) with \(\beta:=h(1)\ge0\).

For the exponent, put \(\psi(\rho):=Y(0,e_1;\rho)\), which is positive and non-decreasing on \((0,1/2)\) by Proposition~\ref{prop:SS}. By \eqref{eq:scaling}, \(\psi(\rho/2)/\psi(\rho)=g_2(\rho)\to2^{-\beta}\). Fix \(\rho_0\in(0,1/2)\). Then
\[
 \log\psi(2^{-k}\rho_0)=\log\psi(\rho_0)+\sum_{i<k}\log g_2(2^{-i}\rho_0)=-k\beta\log2+o(k)\qquad(k\to\infty).
\]
For \(2^{-k-1}\rho_0\le\rho\le2^{-k}\rho_0\), monotonicity gives \(\log\psi(2^{-k-1}\rho_0)\le\log\psi(\rho)\le\log\psi(2^{-k}\rho_0)\), and \(\log\rho=-k\log2+O(1)\). Hence \(\log\psi(\rho)/\log\rho\to\beta\).
\end{proof}

\subsection{Comparison with a continuum one-arm event}\label{sec:sandwich}

For \(z\in\C\) and \(0<\rho<s\) let
\[
 O_z(\rho,s):=\bigl\{\text{no loop }L\in\Gamma\text{ satisfies }L\subset B_s(z)\text{ and }\overline B_\rho(z)\subset\Int L\bigr\},\qquad O(\rho,s):=O_0(\rho,s).
\]
By (C2), \(\PP[O_z(\rho,s)]=\PP[O(\rho,s)]\). On \(\delta\Sq\), let \(A_z(\rho,s)\) be the event that an open path joins a vertex in \(B_\rho(z)\) to a vertex outside \(B_s(z)\), and \(A^*_z(\rho,s)\) the event that a dual-open path joins a dual vertex in \(B_\rho(z)\) to a dual vertex outside \(B_s(z)\). The mesh \(\delta\) is suppressed from this notation.

\begin{lemma}[Upper comparison]\label{lem:upper}
There is \(s_1>0\) such that for \(0<s\le s_1\) and \(0<\rho<s/4\),
\[
 Y(0,e_1;\rho)\le2\,\PP[O(2\rho,s/2)]^2 .
\]
\end{lemma}

\begin{proof}
Let \(K_0\ge1\), \(c_{\rm mix}\) and \(r_0\) be the constants of Proposition~\ref{prop:mix} for \(\Sq\), and \(s_1:=1/(4K_0+4)\).

\emph{Step 1: decoupling.} An open cluster with vertices in \(B_\rho(0)\) and in \(B_\rho(e_1)\) contains an open path between them, which leaves \(B_s(0)\) and \(B_s(e_1)\). Hence \(Y^{\Sq}_\delta(0,e_1;\rho)\le\phi^\delta_{\Sq}[A_0(\rho,s)\cap A_{e_1}(\rho,s)]\). Stopping such a path at its first vertex outside \(B_s(z)\) shows that \(A_z(\rho,s)\) depends only on the edges with both endpoints in \(B_{s+2\delta}(z)\). In the lattice units of \(\delta\Sq\), with \(r:=2s/\delta\) and \(R:=K_0r\), the event \(A_0(\rho,s)\) therefore depends only on \(E(\Lambda_r(0))\), and the event \(A_{e_1}(\rho,s)\) depends only on edges outside \(E(\Lambda_R(0))\), because \((2K_0+1)s<1/2<1-2\delta\); here and below \(\delta<s/2\). By the DLR property, given the edges outside \(E(\Lambda_R(0))\), the law of \(E(\Lambda_R(0))\) is \(\phi^\xi_{\Lambda_R(0)}\) for the induced boundary condition \(\xi\). For \(\delta\) small we have \(r\ge r_0\), and Proposition~\ref{prop:mix} with \(H=\Lambda_R(0)\) gives \(\phi^\xi_H[A_0(\rho,s)]\le(1+K_0^{-c_{\rm mix}})\,\phi^\psi_H[A_0(\rho,s)]\) for every boundary condition \(\psi\). Averaging over \(\psi\) distributed as the induced boundary condition gives \(\phi^\xi_H[A_0(\rho,s)]\le2\,\phi^\delta_{\Sq}[A_0(\rho,s)]\), and therefore
\[
 Y^{\Sq}_\delta(0,e_1;\rho)\le2\,\phi^\delta_{\Sq}[A_0(\rho,s)]\,\phi^\delta_{\Sq}[A_{e_1}(\rho,s)].
\]

\emph{Step 2: transfer.} Let \(\delta_n\to0\), and pass to a subsequence as in Setup~\ref{setup:coupling}, with the configurations at mesh \(\delta_n\) coupled to \(\Gamma\). Suppose that \(O(2\rho,s/2)\) fails: some \(L\in\Gamma\) satisfies \(L\subset B_{s/2}\) and \(\overline B_{2\rho}\subset\Int L\). For \(n\) large, \(\eps_n<\rho\) and \(\|L\|_\infty<1/\eps_n\), so \(L\) has a partner \(\ell\in\cL_n\), and \(\ell\subset B_{s/2+\eps_n}\subset B_s\). Every \(z\in\overline B_\rho\) has \(\dist(z,L)>\rho>\eps_n\), so the winding number of \(\ell\) about \(z\) is \(\pm\) that of \(L\), which is non-zero (Section~\ref{sec:CN}); thus \(\overline B_\rho\subset\Int\ell\). Loops do not meet open edges (Section~\ref{sec:loops-def} and the proof of Lemma~\ref{lem:L1}), and an open path from a vertex in \(B_\rho\subset\Int\ell\) to a vertex outside \(B_s\supset\conv\ell\supset\Int\ell\) would meet \(\ell\). So, almost surely on the complement of \(O(2\rho,s/2)\), the event \(A_0(\rho,s)\) fails at mesh \(\delta_n\) for all large \(n\). By the reverse Fatou lemma, \(\limsup_n\phi^{\delta_n}_{\Sq}[A_0(\rho,s)]\le\PP[O(2\rho,s/2)]\). Every sequence \(\delta\to0\) has a subsequence of this kind, so \(\limsup_{\delta\to0}\phi^\delta_{\Sq}[A_0(\rho,s)]\le\PP[O(2\rho,s/2)]\). In the same way \(\limsup_{\delta\to0}\phi^\delta_{\Sq}[A_{e_1}(\rho,s)]\le\PP[O_{e_1}(2\rho,s/2)]=\PP[O(2\rho,s/2)]\).

\emph{Step 3.} By Proposition~\ref{prop:SS}, \(Y(0,e_1;\rho)=\lim_{\delta\to0}Y^{\Sq}_\delta(0,e_1;\rho)\le2\,\PP[O(2\rho,s/2)]^2\).
\end{proof}

\begin{lemma}[Lower comparison]\label{lem:lower}
For \(0<s\le1/16\) there is \(c(s)>0\) such that for \(0<\rho<s/8\),
\[
 Y(0,e_1;\rho)\ge c(s)\,\PP[O(\rho/8,4s)]^2 .
\]
\end{lemma}

\begin{proof}
\emph{Step 1: gluing.} For \(z\in\{0,e_1\}\) let \(C_z\) be the event that \(\delta\Sq\) has an open circuit inside \(B_s(z)\) surrounding \(\overline B_{s/2}(z)\). Corollary~\ref{cor:rsw}(a) with parameter \(5/4\), applied in lattice units at the scale \(s/(2\delta)\) around \(z/\delta\), gives an open circuit in the band between the squares of half-sides \(\frac{35}{64}s\) and \(\frac{37}{64}s\) around \(z\), surrounding the inner square; the band lies in \(B_s(z)\setminus\overline B_{s/2}(z)\) because \(\frac{35}{64}>\frac12\) and \(\sqrt2\cdot\frac{37}{64}<1\). The bound of Corollary~\ref{cor:rsw}(a) holds conditionally on the outside, so by the DLR property \(\phi^\delta_{\Sq}[C_z]\ge c_0(5/4)\) for \(\delta\) small. Let \(\mathcal H\) be the event of an open crossing of the rectangle \([-s,1+s]\times[-s/4,s/4]\) between its two short sides; by Proposition~\ref{prop:rsw} and the DLR property, \(\phi^\delta_{\Sq}[\mathcal H]\ge c_{\mathcal H}(s)>0\) for \(\delta\) small. The events \(A_0(\rho,s)\), \(A_{e_1}(\rho,s)\), \(C_0\), \(C_{e_1}\) and \(\mathcal H\) are increasing, so by FKG their intersection has probability at least \(c'(s)\,\phi^\delta_{\Sq}[A_0(\rho,s)]\,\phi^\delta_{\Sq}[A_{e_1}(\rho,s)]\), with \(c'(s):=c_0(5/4)^2c_{\mathcal H}(s)\). On the intersection, an arm of \(A_z(\rho,s)\) starts inside the circuit of \(C_z\), as \(\rho<s/2\), and ends outside it, so it meets the circuit. The crossing of \(\mathcal H\) passes through points \((0,y)\) and \((1,y')\) with \(|y|,|y'|\le s/4\), which lie inside the two circuits, and its ends, on the lines \(\{-s\}\times\R\) and \(\{1+s\}\times\R\), lie outside them; so it meets both circuits. Edges of a planar graph meet only at common vertices, so one open cluster has vertices in \(B_\rho(0)\) and in \(B_\rho(e_1)\), and
\[
 Y^{\Sq}_\delta(0,e_1;\rho)\ge c'(s)\,\phi^\delta_{\Sq}[A_0(\rho,s)]\,\phi^\delta_{\Sq}[A_{e_1}(\rho,s)].
\]

\emph{Step 2: planar duality.} Fix \(z\in\{0,e_1\}\), let \(\delta<\rho/16\), and suppose that neither \(A_z(\rho/2,2s)\) nor \(A^*_z(\rho/2,2s)\) occurs. Then the open clusters of the vertices in \(B_{\rho/2}(z)\) have all their vertices in \(B_{2s}(z)\). Let \(X\) be the union of these clusters, seen as sets of vertices and open edges, and of the closed faces of \(\delta\Sq\) whose vertices all lie in \(B_{\rho/2}(z)\). Every face meeting \(B_{\rho/2-2\delta}(z)\) has diameter at most \(2\delta\), so all its vertices lie in \(B_{\rho/2}(z)\); hence one component \(X_0\) of \(X\) contains \(B_{\rho/2-2\delta}(z)\). An edge with one endpoint in \(X_0\) and the other outside is closed, so by planar duality the outer boundary of \(X_0\) is traced by a dual-open circuit \(c_d\), which lies in \(B_{2s+2\delta}(z)\) and surrounds \(B_{\rho/2-2\delta}(z)\). In the same way the dual clusters of the dual vertices in \(B_{\rho/2}(z)\) give an open circuit \(c_p\) in \(B_{2s+2\delta}(z)\) surrounding \(B_{\rho/2-2\delta}(z)\). A primal and a dual edge meet only at their common midpoint, and not both are open, so \(c_p\) and \(c_d\) are disjoint, and they are nested. If \(c_d\subset\Int c_p\), the dual-open cluster of \(c_d\) cannot cross \(c_p\), so its outer loop \(\ell\) (Lemma~\ref{lem:L1}(a)), which does not meet open edges, lies in \(\Int c_p\subset B_{2s+2\delta}(z)\); it lies in the unbounded component of the complement of the cluster, so it surrounds \(c_d\) and hence \(B_{\rho/2-2\delta}(z)\). If \(c_p\subset\Int c_d\), the same holds with primal and dual exchanged. In both cases some loop \(\ell\) satisfies \(\ell\subset B_{2s+2\delta}(z)\) and \(B_{\rho/2-2\delta}(z)\subset\Int\ell\).

Now let \(\delta_n\to0\) along a sequence on which \(\phi^{\delta}_{\Sq}[A_z(\rho,s)]\) tends to its limit inferior, and pass to a subsequence as in Setup~\ref{setup:coupling}. For \(n\) large, a loop \(\ell\in\cL_n\) as above has a partner \(L\in\Gamma\) (two-sidedness of \(\du_{\rm CN}\)) with \(\du(\ell,L)<\eps_n<\rho/8\). Then \(L\subset B_{2s+2\delta_n+\eps_n}(z)\subset B_{4s}(z)\), and every \(w\in\overline B_{\rho/8}(z)\) has \(\dist(w,\ell)\ge3\rho/8-2\delta_n>\eps_n\), so \(w\in\Int L\) (Section~\ref{sec:CN}): \(O_z(\rho/8,4s)\) fails. Hence, almost surely, \(\one\{O_z(\rho/8,4s)\}\le\one\{A_z(\rho/2,2s)\}+\one\{A^*_z(\rho/2,2s)\}\) at mesh \(\delta_n\) for all large \(n\). By self-duality (Section~\ref{sec:setting}), \(\phi^\delta_{\Sq}[A^*_z(\rho/2,2s)]=\phi^\delta_{\Sq}[A_{z-\delta h}(\rho/2,2s)]\le\phi^\delta_{\Sq}[A_z(\rho/2+\delta,2s-\delta)]\), and for \(\delta\) small both \(A_z(\rho/2,2s)\) and \(A_z(\rho/2+\delta,2s-\delta)\) are contained in \(A_z(\rho,s)\). By Fatou's lemma,
\[
 \PP[O_z(\rho/8,4s)]\le\liminf_n\Bigl(\phi^{\delta_n}_{\Sq}[A_z(\rho/2,2s)]+\phi^{\delta_n}_{\Sq}[A^*_z(\rho/2,2s)]\Bigr)\le2\liminf_{\delta\to0}\phi^\delta_{\Sq}[A_z(\rho,s)].
\]

\emph{Step 3.} By Proposition~\ref{prop:SS} and Steps~1 and~2 at \(z=0\) and \(z=e_1\),
\begin{align*}
 Y(0,e_1;\rho)=\lim_{\delta\to0}Y^{\Sq}_\delta(0,e_1;\rho)&\ge c'(s)\liminf_{\delta\to0}\phi^\delta_{\Sq}[A_0(\rho,s)]\,\liminf_{\delta\to0}\phi^\delta_{\Sq}[A_{e_1}(\rho,s)]\\
 &\ge\frac{c'(s)}4\,\PP[O(\rho/8,4s)]^2. \qedhere
\end{align*}
\end{proof}

\subsection{Inputs on the nested CLE\texorpdfstring{\(_4\)}{4} in a disc}\label{sec:cle-inputs}

For a simply connected domain \(D\ne\C\) and \(z\in D\), \(\operatorname{CR}(z,D)\) denotes the conformal radius of \(D\) seen from \(z\). For \(n\ge1\), \(\PP_{n\mathbb U}\) denotes the law of the nested CLE\(_4\) in the disc \(n\mathbb U\) of radius \(n\), which is the nested CLE\(_4\) of \cite{kw} and, by (C4), that of \cite{ssw} and \cite{mww}. Let \(\gamma_0:=\partial(n\mathbb U)\), let \(\gamma_j\) be the \(j\)-th outermost loop surrounding \(0\), and put
\[
 T_j:=-\log\operatorname{CR}(0,\Int\gamma_j)\quad(T_0=-\log n),\qquad X_j:=T_j-T_{j-1}\quad(j\ge1).
\]
We use the following statements.
\begin{enumerate}
\item[(K1)] \cite[Section~3.1, item~3, p.~11]{kw}: \emph{``if we focus only the loops that surround the origin \((\gamma_1,\gamma_2,\dots):=(\gamma_1(0),\gamma_2(0),\dots)\), we get a Markov chain with kernel \(Q_{\to e}\). We can now define the random variables \(\xi_1=\rho(D)-\rho(\gamma_1)\) and for all \(j\ge2\), \(\xi_j=\rho(\gamma_{j-1})-\rho(\gamma_j)\) corresponding to the successive jumps of the log-conformal radii. These are i.i.d.\ positive random variables''}. Here \(\rho(\cdot)\) is the log conformal radius seen from the origin, so \(\xi_j=X_j\).
\item[(K2)] \cite[Section~3.2, pp.~13--14]{kw}: \emph{``The law of the part of the nested loop soup in the disc \(n\mathbb U\) that is contained in a finite ball of radius \(r>0\) does converge when \(n\to\infty\) to a limit''}; the proof notes that \emph{``it is possible to couple the nested CLE in \(n\mathbb U\) with the nested CLE in \(n'\mathbb U\), so that with a large probability (that tends to 1 when \(n,n'\to\infty\)) they coincide inside the disc of radius \(r\)''}; and \emph{``The above convergence enables to define the full-plane nested CLE (started from \(\infty\)) to be the law on nested loops in the entire plane that coincide with the limit inside each disc of radius \(r\).''}
\item[(S1)] \cite[Proposition~1, p.~2]{ssw}, for a CLE\(_\kappa\) in a bounded simply connected domain \(D\), \(8/3<\kappa<8\): \emph{``For \(z\in D\) and \(k=1,2,3,\dots\), define \(B^z_k:=\log\operatorname{CR}(A^z_{k-1},z)-\log\operatorname{CR}(A^z_k,z)\). For any fixed \(z\), the \(B^z_k\)'s are i.i.d.\ random variables.''} Here \(A^z_0=D\) and \(A^z_k\) is the component containing \(z\) of the complement of the \(k\)-th outermost loop surrounding \(z\) \cite[pp.~1--2]{ssw}, so \(B^0_k=X_k\).
\item[(S2)] \cite[Theorem~1, p.~3]{ssw}: \emph{``Let \(f_\kappa\) denote the density function for the first time that a standard Brownian motion started at \(0\) exits the interval \((-2\pi/\sqrt\kappa,2\pi/\sqrt\kappa)\). Then for \(8/3<\kappa<8\), the density function for \(B^z_k\) is \(\frac{d}{dx}\Pr[B^z_k<x]=-f_\kappa(x)\cos(4\pi/\kappa)\exp\bigl(\frac{(\kappa-4)^2}{8\kappa}x\bigr)\).''}
\item[(S3)] \cite[(3), p.~2]{ssw}, which follows from Theorem~1 \cite[p.~3]{ssw}: \emph{``\[
 \E[\exp(\lambda B^z_k)]=-\cos(4\pi/\kappa)\big/\cos\Bigl(\pi\sqrt{(1-4/\kappa)^2+8\lambda/\kappa}\Bigr),
\]
for \(\lambda\) satisfying \(\operatorname{Re}\lambda<1-2/\kappa-3\kappa/32\).''}
\item[(M1)] \cite[Corollary~2.2, p.~7]{mww}: \emph{``If \(D\subsetneq\C\) is a simply connected domain, \(z\in D\), and \(f\colon\mathbb D\to D\) is a conformal map sending \(0\) to \(z\), then the inradius \(\operatorname{inrad}(z;D):=\inf_{w\in\C\setminus D}|z-w|\) and the conformal radius \(\operatorname{CR}(z;D):=|f'(0)|\) satisfy \(\operatorname{inrad}(z;D)\le\operatorname{CR}(z;D)\le4\operatorname{inrad}(z;D)\).''}
\item[(M2)] \cite[(2.1a), (2.1b) and Corollary~2.4, p.~7]{mww}, for the CLE\(_\kappa\) in a proper simply connected domain \(D\), \(z\in D\), and \(\mathcal L^j_z\) the \(j\)-th outermost loop surrounding \(z\): \emph{``\(J^\cap_{z,r}:=\min\{j\ge1:\mathcal L^j_z\cap B(z,r)\ne\varnothing\}\)''}, \emph{``\(J^\subset_{z,r}:=\min\{j\ge1:\mathcal L^j_z\subset B(z,r)\}\)''}, and \emph{``Corollary~2.4. \(J^\subset_{z,r}-J^\cap_{z,r}\) is stochastically dominated by \(2\widetilde N\) where \(\widetilde N\) is a geometric random variable with parameter \(p=p(\kappa)>0\) which depends only on \(\kappa\in(8/3,8)\).''}
\item[(M3)] \cite[Lemma~2.5, p.~7]{mww}: \emph{``Suppose \(\{X_j\}_{j\in\mathbb N}\) are nonnegative i.i.d.\ random variables for which \(\E[X_1]>0\) and \(\E[e^{\lambda_0X_1}]<\infty\) for some \(\lambda_0>0\). Let \(S_n=\sum_{j=1}^nX_j\) and \(\tau_x=\inf\{n\ge0:S_n\ge x\}\). Then there exists \(C>0\) (depending on the law of \(X_1\) and \(\lambda_0\)) such that \(\PP[S_{\tau_x}-x\ge\alpha]\le C\exp(-\lambda_0\alpha)\) for all \(x\ge0\) and \(\alpha>0\).''}
\end{enumerate}

We read ``coincide inside the disc of radius \(r\)'' in (K2) as: the sets of loops contained in \(B_r\) agree. The coupling then shows that, as \(n\to\infty\), the laws under \(\PP_{n\mathbb U}\) of the set of loops contained in \(B_r\) converge in total variation, and by (K2) and Section~\ref{sec:cle-facts} the full-plane ensemble \(\Gamma\) has the limit laws. Hence, for every \(r<\infty\) and every event \(E\) determined by the set of loops contained in \(B_r\),
\begin{equation}\label{eq:local-limit}
 \PP[E]=\lim_{n\to\infty}\PP_{n\mathbb U}[E].
\end{equation}
At \(\kappa=4\), (K1) and (S1) say that \(X_1,X_2,\dots\) are i.i.d.\ and positive. In (S2), \(-\cos(4\pi/\kappa)=1\) and the exponential factor equals \(1\), so \(X_1\) has the law of the exit time \(\tau\) of a standard Brownian motion \(W\) from \((-\pi,\pi)\). In (S3), \(1-2/\kappa-3\kappa/32=1/8\), so
\begin{equation}\label{eq:mgf}
 M(\lambda):=\E[e^{\lambda X_1}]=\frac1{\cos(\pi\sqrt{2\lambda})}<\infty\qquad(0\le\lambda<1/8).
\end{equation}
Moreover
\begin{equation}\label{eq:tail}
 \overline F(t):=\PP[X_1>t]\ge e^{-t/8}\qquad(t\ge0).
\end{equation}
Indeed, by It\^o's formula \(u\mapsto e^{u/8}\cos(W_u/2)\) is a local martingale, bounded by \(e^{t/8}\) on \([0,t\wedge\tau]\), so optional stopping and \(\cos(\pm\pi/2)=0\) give \(1=\E[e^{(t\wedge\tau)/8}\cos(W_{t\wedge\tau}/2)]=e^{t/8}\E[\cos(W_t/2);\tau>t]\le e^{t/8}\PP[\tau>t]\).

\subsection{The one-arm exponent}\label{sec:onearm}

\begin{lemma}\label{lem:onearm}
There is \(c>0\), and for every \(\lambda<1/8\) there is \(C_\lambda<\infty\), such that for \(0<\rho<s/4\),
\[
 c\,(\rho/s)^{1/8}\le\PP[O(\rho,s)]\le C_\lambda(\rho/s)^\lambda .
\]
\end{lemma}

\begin{proof}
In \(n\mathbb U\), define \(O(\rho,s)\) as in Section~\ref{sec:sandwich} with the loops of the nested CLE\(_4\) in \(n\mathbb U\) in place of \(\Gamma\). This event is determined by the loops contained in \(B_s\), so \(\PP[O(\rho,s)]=\lim_n\PP_{n\mathbb U}[O(\rho,s)]\) by \eqref{eq:local-limit}. Write \(S_j:=T_j-T_0=X_1+\dots+X_j\).

\emph{Lower bound.} Let \(n\ge4s\), \(L:=-\log(4s)\) and \(L':=-\log\rho>L\). Suppose that \(T_{j-1}\le L\) and \(T_j>L'\) for some \(j\ge1\). By (M1), \(\dist(0,\gamma_{j-1})\ge\operatorname{CR}(0,\Int\gamma_{j-1})/4\ge s\), so \(B_s\subset\Int\gamma_{j-1}\), and the loops \(\gamma_i\), \(1\le i\le j-1\), surround \(B_s\) and are not contained in it. Also \(\dist(0,\gamma_j)\le\operatorname{CR}(0,\Int\gamma_j)<\rho\), so neither \(\gamma_j\) nor the loops \(\gamma_i\), \(i>j\), which lie in \(\Int\gamma_j\), surround \(\overline B_\rho\). A loop surrounding \(\overline B_\rho\) surrounds \(0\), hence is some \(\gamma_i\). So \(O(\rho,s)\) holds. These events are disjoint for different \(j\), \(\{T_{j-1}\le L\}\) is determined by \(X_1,\dots,X_{j-1}\), and \(X_j\) is independent of them. With \eqref{eq:tail} and \(\sigma:=\min\{j:T_j>L\}\),
\[
 \PP_{n\mathbb U}[O(\rho,s)]\ge\sum_{j\ge1}\E\bigl[\one\{T_{j-1}\le L\}\,\overline F(L'-T_{j-1})\bigr]\ge\E\bigl[e^{-(L'-T_{\sigma-1})/8}\bigr]=\Bigl(\frac\rho{4s}\Bigr)^{1/8}\E\bigl[e^{-U/8}\bigr],
\]
where \(U:=L-T_{\sigma-1}\ge0\). The undershoot \(U\) is at most the jump \(X_\sigma\). With \(x:=L-T_0\ge0\) and \(h(u):=\E[X_1;X_1>u]\), which is non-increasing,
\begin{align*}
 \E[X_\sigma]&=\sum_{j\ge1}\E\bigl[\one\{S_{j-1}\le x\}\,h(x-S_{j-1})\bigr]\\
 &\le\sum_{i\ge0}\E\bigl[\#\{j\ge0:S_j\in(x-i-1,x-i]\}\bigr]\,h(i)\le U_1\,\E[X_1(X_1+1)],
\end{align*}
where \(U_1:=\E[\#\{j\ge0:S_j\le1\}]\) bounds the expected number of visits of \((S_j)\) to any interval of length one, by the strong Markov property at the first visit, and \(\sum_{i\ge0}h(i)=\E[X_1\,\#\{i\ge0:i<X_1\}]\le\E[X_1(X_1+1)]\). Here \(U_1<\infty\), since \(\PP[S_j\le1]\le e\,\E[e^{-X_1}]^j\) with \(\E[e^{-X_1}]<1\), and \(\E[X_1(X_1+1)]<\infty\) by \eqref{eq:mgf}. By Jensen's inequality, \(\E[e^{-U/8}]\ge\exp(-U_1\E[X_1(X_1+1)]/8)=:c_2>0\), a constant independent of \(n\), \(\rho\) and \(s\). Letting \(n\to\infty\) gives the lower bound with \(c:=4^{-1/8}c_2\).

\emph{Upper bound.} By (C2), \(\PP[O(\rho,s)]=\PP[O(\rho/s,1)]\), so we may take \(s=1\) and \(0<\rho<1/4\). For \(\lambda\le0\) the bound is trivial, so fix \(\lambda\in(0,1/8)\), \(r>1\) and an integer \(k\ge1\), and put \(\ell:=\log(1/(4\rho))>0\). Let \(\mathcal K_r\) be the number of loops that are contained in \(B_r\), meet \(\overline B_1\) and have diameter at least \(1/2\); it is a function of the loops contained in \(B_r\). For \(n>r\) let \(E_3\) be the event that some \(\gamma_j\), \(j\ge1\), satisfies \(\operatorname{CR}(0,\Int\gamma_j)<1\) and \(\gamma_j\not\subset B_r\). We claim that
\[
 O(\rho,1)\subset\bigl\{\#\{j:T_j\in(0,\ell)\}\le k\bigr\}\cup\{\mathcal K_r>k\}\cup E_3 .
\]
If \(T_j\in(0,\ell)\), then \(\rho<\operatorname{CR}(0,\Int\gamma_j)/4\le\dist(0,\gamma_j)\le\operatorname{CR}(0,\Int\gamma_j)<1\) by (M1), so \(\gamma_j\) surrounds \(\overline B_\rho\) and meets \(B_1\). On \(O(\rho,1)\) it is not contained in \(B_1\), so it also meets \(\C\setminus B_1\), and since it surrounds \(0\) it has diameter at least \(1\). Off \(E_3\) it lies in \(B_r\), so it is counted in \(\mathcal K_r\). This proves the claim. We bound the three events.

(a) Let \(\tau:=\min\{j:T_j>0\}\). If at most \(k\) of the \(T_j\) lie in \((0,\ell)\), then \(T_{\tau+k}\ge\ell\). Now \(T_{\tau+k}=V+S'_k\), where \(V:=T_\tau\) is the overshoot of the walk over the level \(0\) (ties have probability zero, as \(X_1\) has a density) and \(S'_k\) is a sum of \(k\) increments independent of \(V\). By (M3), applied to \((S_j)\) at the level \(x=\log n\ge0\) with some \(\lambda_0\in(\lambda,1/8)\) (allowed by \eqref{eq:mgf}), \(\PP[V\ge\alpha]\le Ce^{-\lambda_0\alpha}\) for \(\alpha>0\), so \(\E[e^{\lambda V}]\le C_\lambda\) uniformly in \(n\). Hence
\[
 \PP_{n\mathbb U}\bigl[\#\{j:T_j\in(0,\ell)\}\le k\bigr]\le e^{-\lambda\ell}\,\E[e^{\lambda V}]\,M(\lambda)^k\le C_\lambda M(\lambda)^k(4\rho)^\lambda .
\]
(b) By \eqref{eq:local-limit}, \(\PP_{n\mathbb U}[\mathcal K_r>k]\to\PP[\mathcal K_r>k]\) as \(n\to\infty\). Every loop counted in \(\mathcal K_r\) meets \(\overline B_2\) and has diameter at least \(1/2\), so \(\mathcal K_r\le\cN(1,1)\) in the notation of Proposition~\ref{prop:LF}, and \(\PP[\mathcal K_r>k]\le C_{\rm LF}e^{-c_{\rm LF}k\log k}\), where \(C_{\rm LF},c_{\rm LF}\) are the constants of Proposition~\ref{prop:LF} for \(R=\eps_0=1\).

(c) Let \(\gamma_j\) be as in \(E_3\). Since \(\dist(0,\gamma_j)\le\operatorname{CR}(0,\Int\gamma_j)<1<r\), we have \(j\ge J^\cap_{0,r}\) in the notation of (M2) for \(D=n\mathbb U\); since \(\gamma_j\not\subset B_r\), and all loops inside a loop contained in \(B_r\) are contained in \(B_r\), we have \(j<J^\subset_{0,r}\). Suppose that \(J^\subset_{0,r}-J^\cap_{0,r}<m\) for an integer \(m\ge1\). Then \(j\le J^\cap_{0,r}+m-2\), and \(i:=J^\cap_{0,r}-1\) satisfies \(B_r\subset\Int\gamma_i\) (for \(i=0\) because \(n>r\), and for \(i\ge1\) because \(\gamma_i\) surrounds \(0\) and does not meet \(B_r\)), so \(T_i\le-\log r\) by (M1), while \(T_{i+m-1}\ge T_j>0\). With \(\sigma_r:=\min\{i:T_i>-\log r\}\) we get \(i<\sigma_r\), and therefore \(T_{\sigma_r+m-1}>0\). Now \(T_{\sigma_r+m-1}=-\log r+V_r+S''_{m-1}\), where \(V_r\) is the overshoot over the level \(-\log r\) and \(S''_{m-1}\) is a sum of \(m-1\) increments independent of \(V_r\); by (M3) at the level \(x=\log(n/r)>0\) with some \(\lambda_0\in(1/16,1/8)\), \(\E[e^{V_r/16}]\le C\) uniformly in \(n\). By (M2) and \(M(1/16)\ge1\),
\[
 \PP_{n\mathbb U}(E_3)\le\PP[2\widetilde N\ge m]+\PP[V_r+S''_{m-1}>\log r]\le(1-p)^{m/2-1}+C\,r^{-1/16}M(1/16)^m .
\]
Choose \(a>0\) with \(a\log M(1/16)\le1/32\), and \(m:=\lceil a\log r\rceil\). Then \(\PP_{n\mathbb U}(E_3)\le C_3r^{-\theta}\) with \(\theta:=\min(a|\log(1-p)|/2,1/32)>0\), uniformly in \(n>r\).

\emph{Conclusion.} By the claim and (a)--(c), for \(n>r\),
\[
 \PP_{n\mathbb U}[O(\rho,1)]\le C_\lambda M(\lambda)^k(4\rho)^\lambda+\PP_{n\mathbb U}[\mathcal K_r>k]+C_3r^{-\theta},
\]
and letting \(n\to\infty\),
\[
 \PP[O(\rho,1)]\le C_\lambda M(\lambda)^k(4\rho)^\lambda+C_{\rm LF}e^{-c_{\rm LF}k\log k}+C_3r^{-\theta}.
\]
Take \(r:=\rho^{-1/(8\theta)}\) and \(k:=\lceil A\log(1/\rho)/\log\log(1/\rho)\rceil\) with \(A:=1/(4c_{\rm LF})\). As \(\rho\to0\), \(c_{\rm LF}k\log k\ge(\frac14-o(1))\log(1/\rho)\), so the second term is at most \(C_{\rm LF}\rho^{1/8}\) for small \(\rho\); the third term equals \(C_3\rho^{1/8}\); and \(M(\lambda)^k=\rho^{-o(1)}\). Hence \(\PP[O(\rho,1)]\le C_\lambda\rho^{\lambda-o(1)}+(C_{\rm LF}+C_3)\rho^{1/8}\) for small \(\rho\), and the bound for \(\rho\) bounded away from \(0\) follows by enlarging the constant. Since \(\lambda<1/8\) is arbitrary, the upper bound holds for every \(\lambda<1/8\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:ratio}}

Fix \(s:=\min(s_1,1/16)\), with \(s_1\) from Lemma~\ref{lem:upper}. For \(0<\rho<s/16\) and \(\lambda<1/8\), Lemma~\ref{lem:upper} and the upper bound of Lemma~\ref{lem:onearm} at \((2\rho,s/2)\) give
\[
 Y(0,e_1;\rho)\le2C_\lambda^2(4\rho/s)^{2\lambda},
\]
and Lemma~\ref{lem:lower} and the lower bound of Lemma~\ref{lem:onearm} at \((\rho/8,4s)\) give
\[
 Y(0,e_1;\rho)\ge c(s)\,c^2\,(\rho/(32s))^{1/4}.
\]
Hence \(\lim_{\rho\to0}\log Y(0,e_1;\rho)/\log\rho=1/4\), and \(\beta=1/4\) in Lemma~\ref{lem:power}: \(Y(0,re_1;\rho)/Y(0,e_1;\rho)\to r^{-1/4}\) for every \(r>0\). For \(x\ne0\) and \(|e|=1\), rotation invariance (Proposition~\ref{prop:SS}) gives \(Y(0,x;\rho)=Y(0,|x|e_1;\rho)\) and \(Y(0,e;\rho)=Y(0,e_1;\rho)\). \qed

\begin{remark}
Only the exponent of \(Y(0,e_1;\rho)\) is computed: the existence of the limit in Lemma~\ref{lem:exist} and exact scale invariance turn it into the exact power law. Lemma~\ref{lem:onearm} is the expected one-arm exponent of CLE\(_4\), \(2-15/8\), where \(15/8=3\kappa/32+1+2/\kappa\) at \(\kappa=4\) is the expectation dimension of the gasket of a CLE\(_\kappa\) in the unit disc computed by Schramm, Sheffield and Wilson \cite[Theorem~2, p.~3]{ssw}. Its lower bound is a renewal argument. For the upper bound in the nested full-plane ensemble we use the loop-count tail of Proposition~\ref{prop:LF}, which controls the loops that cross \(\partial B_1\) many times.
\end{remark}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Let \(r:=|x-y|\) and \(d_0:=\min(r,1)/5\), and let \(K\), \(u_0\) be the constants of Proposition~\ref{prop:R} at \(q=4\). Fix \(\rho\in(0,d_0)\) with \((\rho/d_0)^{1/3}\le1/(2K)\). For \(\delta\) small, \(|v_\delta-w_\delta|\ge4d_0\), \(|\delta t_\delta|\ge4d_0\) and \(\delta\le\rho/u_0\). Proposition~\ref{prop:factor}, applied to the pairs \((v_\delta,w_\delta)\), \((v_\delta,v_\delta+\delta t_\delta)\) and \((w_\delta,w_\delta+\delta t_\delta)\), together with \(\theta_\delta(v+\delta t_\delta,\rho)=\theta_\delta(v,\rho)>0\), gives
\[
 \frac{\phi^\delta[v_\delta\lra w_\delta]}{a_\delta(v_\delta)\,a_\delta(w_\delta)}
 =\frac{1+\eps_1}{\bigl((1+\eps_2)(1+\eps_3)\bigr)^{1/2}}\cdot
 \frac{Y^G_\delta(v_\delta,w_\delta;\rho)}{\bigl(Y^G_\delta(v_\delta,v_\delta+\delta t_\delta;\rho)\,Y^G_\delta(w_\delta,w_\delta+\delta t_\delta;\rho)\bigr)^{1/2}},
\]
with \(|\eps_i|\le C(\rho/d_0)^c\). The local factors cancel exactly because \(\theta_\delta\) is constant on \(T\)-orbits and the same \(d_0\), hence the same \(\rho'\), is used for the three pairs. As \(\delta\to0\), \(v_\delta+\delta t_\delta\to x+e_1\) and \(w_\delta+\delta t_\delta\to y+e_1\). Since \(\rho<\min(r,1)/2\), Corollary~\ref{cor:SG} gives
\begin{gather*}
 Y^G_\delta(v_\delta,w_\delta;\rho)\to Y(x,y;\rho),\\
 Y^G_\delta(v_\delta,v_\delta+\delta t_\delta;\rho)\to Y(x,x+e_1;\rho),\qquad Y^G_\delta(w_\delta,w_\delta+\delta t_\delta;\rho)\to Y(y,y+e_1;\rho).
\end{gather*}
By translation and rotation invariance (Proposition~\ref{prop:SS}), \(Y(x,x+e_1;\rho)=Y(y,y+e_1;\rho)=Y(0,e_1;\rho)\) and \(Y(x,y;\rho)=Y(0,re_1;\rho)\), all positive. Hence both the limit superior and the limit inferior of the left side as \(\delta\to0\) lie in
\begin{equation}\label{eq:sandwich}
 \bigl[1-C(\rho/d_0)^c,\ 1+C(\rho/d_0)^c\bigr]\cdot\frac{Y(0,re_1;\rho)}{Y(0,e_1;\rho)}
\end{equation}
for \(\rho\) small. They do not depend on \(\rho\). Letting \(\rho\to0\) and applying Theorem~\ref{thm:ratio} with \(x=re_1\) and \(e=e_1\), both equal \(r^{-1/4}=|x-y|^{-1/4}\). \qed

\section{Scope}\label{sec:scope}

\emph{Role of the inputs.} For \(q>4\) the free measure on a bi-periodic isoradial graph has exponentially decaying connection probabilities \cite[Theorem~1.2]{dlm}, so the box-crossing estimates on which Section~\ref{sec:lattice} rests fail. For isoradial graphs that are not bi-periodic, (H1) is not available, and the local factor of Proposition~\ref{prop:factor} need not be the same at \(v\) and at the reference point \(v+\delta t_\delta\), so the normalization would not cancel it. Without orientations the comparison of Section~\ref{sec:limits} breaks down: the unoriented convergence (H2) on \(G\) would identify the macroscopic loops of \(G\) but not their types, because \(G\) is not self-dual in general; the oriented coupling (H1) supplies the types.

\emph{The normalization.} Theorem~\ref{thm:main} makes no claim about the behaviour of \(a_\delta(v)\) in \(\delta\), which is expected to involve a logarithmic correction at \(q=4\) \cite[p.~3]{cx}, nor about the ratio of the local factors of different orbits. Both cancel in \eqref{eq:main}.

\emph{What is not covered.} We treat only the two-point function in the full plane. Spin correlations at more than two points involve several clusters; we treat them in \cite{p3}, on the same graphs. On the square lattice the multi-point functions of the fuzzy four-state Potts model are computed in \cite{cx}, and the normalized three- and four-point connectivities in \cite{cxz}. Bounded domains are not treated, since convergence in domains of \(G\) is not claimed in \cite{hm}. For \(1\le q<4\), Section~\ref{sec:lattice} holds as stated, but the passage to the limit would need a CLE\(_\kappa\) convergence statement on the square lattice in place of (H2), with an argument excluding doubling, and Section~\ref{sec:Z} would have to be redone at the corresponding value of \(\kappa\).

\appendix
\section{On the proof of (H1)}\label{app:inputs}

This appendix says what the proof of (H1), the coupling of Hansen and Manolescu \cite[Theorem~1.1]{hm}, rests on, and where additional arguments are written out. The strategy and the main steps are those of \cite{hm} and of Duminil-Copin, Kozlowski, Krachun, Manolescu and Oulamara \cite{dkkmo}. In the course of our check we found places where the printed proofs need an additional argument, or give one in outline. Our companion note \cite{note} writes out these steps for every fixed \(q\in[1,4]\), for fixed angles and for a fixed graph. It is a preprint and not refereed. Nothing is claimed there uniformly in \(q\) or as an angle tends to \(0\) or \(\pi\), and (H1) does not need this.

Let \(\mathbb L(\alpha)\) be the square lattice embedded with rhombi of angle \(\alpha\), with its critical isoradial weights. The proof of (H1) uses the following.
\begin{itemize}
\item[(a)] Crossing estimates for lattices whose rows have angles in a fixed compact subset of \((0,\pi)\), with one constant for all sequences of angles \cite[Theorem~3.1]{note}. In \cite[Theorem~2.2]{dkkmo} such an estimate is referred to \cite{dlm}.
\item[(b)] A polynomial rate for the convergence to the incipient infinite cluster in a half-plane, seen from an extremal cell of a large cluster \cite[Theorem~4.1]{note}. This is \cite[Lemma~2.7]{dkkmo}, where the proof is given in outline.
\item[(c)] For fixed \(\alpha\) and \(\beta\), the loops of \(\mathbb L(\beta)\) and \(\mathbb L(\alpha)\) agree at large scales up to a linear map \(M_{\beta,\alpha}\) \cite[Theorem~7.3]{note}. This is \cite[Theorem~1.9]{dkkmo}. The additional arguments concern the resampling near extremal cells and the size of the total error.
\item[(d)] The equality of two drifts \cite[Proposition~8.1]{note}, which for one pair of angles is \cite[Proposition~3.12]{dkkmo}, and the fact that all maps \(M_{\beta,\alpha}\) are the identity \cite[Theorem~9.1]{note}.
\item[(e)] The stability of mesoscopic clusters while a large hexagon is flipped \cite[Proposition~10.2]{note}, which is the case of \cite[Proposition~3.5]{hm} needed for \cite[Theorem~1.1]{hm}; crossing estimates in all graphs which occur on the way \cite[Lemma~10.3]{note}, for \cite[Lemmas~3.2 and~4.5]{hm}; the comparison of loops near the boundary of the hexagon and in strips \cite[Section~10.5]{note}, for \cite[Lemmas~3.4 and~4.5]{hm}; and the passage from \(G\) to a graph with batches of parallel tracks \cite[Section~10.6]{note}, for \cite[Proposition~4.4]{hm}.
\end{itemize}
With these the rest of the proof in \cite{hm} gives (H1) \cite[Theorem~10.1]{note}.

On the square lattice (H1) is not needed. The convergence (H2) on the square lattice uses the rotation invariance of the random-cluster loops for each fixed angle, and so (a) to (d), but not (e).

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and of the preprints on which they rest, and draft the manuscript. These checks do not constitute peer review or formal verification. No person has checked the proofs in this paper or in the companion note \cite{note}.

\end{document}